\documentclass[11pt]{amsart}

\usepackage{cite,amsmath,amsfonts,amssymb,color}
\usepackage{mathrsfs,array}
\usepackage{hyperref} \hypersetup{colorlinks,allcolors=[rgb]{0,0,0}}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage{stmaryrd,mathtools}
\SetSymbolFont{stmry}{bold}{U}{stmry}{m}{n}
\newcommand{\QSPart}[1]{\par\noindent\textup{(#1)}\enspace}

\theoremstyle{plain}
\newtheorem{thmx}{Theorem}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\numberwithin{theorem}{section}

\newcommand{\tu}[1]{\textup{#1}}

\newcommand{\A}{\mathbb A}
\newcommand{\C}{\mathbb C}
\newcommand{\Frob}{\tu{Frob}}
\newcommand{\GL}{{\tu{GL}}}
\newcommand{\GSpin}{\tu{GSpin}}
\newcommand{\GSp}{\tu{GSp}}
\newcommand{\Gal}{{\tu{Gal}}}
\newcommand{\G}{\mathbb G}
\newcommand{\Hom}{\tu{Hom}}
\newcommand{\Lie}{\tu{Lie}\,}
\newcommand{\OO}{\tu{O}}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Res}{\tu{Res}}
\newcommand{\R}{\mathbb R}
\newcommand{\SO}{{\tu{SO}}}
\newcommand{\Spin}{\tu{Spin}}
\newcommand{\Sp}{\tu{Sp}}
\newcommand{\Tr}{\tu{Tr}\,}
\newcommand{\cN}{\mathcal N}
\newcommand{\diag}{{\tu{diag}}}
\newcommand{\lql}{\overline{\Q}_\ell}
\newcommand{\pr}{\tu{pr}}
\newcommand{\simil}{\tu{sim}}
\newcommand{\spin}{\tu{spin}}
\newcommand{\ssimple}{ {\tu{ss}} }
\newcommand{\std}{\tu{std}}
\newcommand{\Cnorm}{\mathrm C}

\usepackage[T1]{fontenc}
\usepackage[expansion=false]{microtype}
\usepackage{xurl}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\mbox{doi:#1}}}
\newcommand{\arxivref}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\allowdisplaybreaks
\DeclareMathOperator{\len}{len}
\DeclareMathOperator{\Nm}{Nm}
\DeclareMathOperator{\Dcris}{D_{\mathrm{cris}}}
\DeclareMathOperator{\Emb}{Emb}
\DeclareMathOperator{\Sat}{Sat}
\newcommand{\val}{v_\ell}
\hypersetup{pdftitle={Coherent approximation on quasi-split symplectic eigenvarieties},
 pdfauthor={Arno Kret and Sug Woo Shin}}

\begin{document}
\title[Quasi-split coherent approximation]{Coherent approximation on quasi-split symplectic eigenvarieties}
\author{Arno Kret}
\author{Sug Woo Shin}
\date{December 2026}
\begin{abstract}
We approximate cohomological Hilbert--Siegel cusp forms on $\GSp_{2n}$, $n\ge2$, with Iwahori invariants above $\ell$ by regular cusp forms at the same tame level.
The congruences hold simultaneously for all integral spherical Hecke operators away from a fixed finite set.
After any finite extension of a completion above $\ell$, the semisimplification of the local standard Galois representation of an approximating form is irreducible or the sum of a line and an irreducible representation.
The global algebraic monodromy contains $\SO_{2n}$ over $\lql$.

We prove a special case, for Hecke eigensystems, of a question of Boxer and Pilloni on lifting coherent classes to the interior eigenvariety.
Starting with bounded slopes, we change the refinement by one simple reflection.
For weights sufficiently deep relative to the bound, the new eigensystem occurs at the same dominant weight on every Bruhat stratum that realizes the representation and satisfies a common sign condition.
This condition is automatic if the completion at the place of the reflection is $\Q_\ell$.
\end{abstract}
\maketitle\raggedbottom\tableofcontents

\section{AI notice}

See the AI notice of our preprint~\cite{GSp}, the same notice applies here. 

\section{The approximation theorems}\label{s:intro}

Fix a totally real field $F$, the group $G\coloneqq\GSp_{2n,F}$ with $n\ge2$, a prime $\ell$, and an isomorphism $\iota:\C\xrightarrow{\sim}\lql$.
Our aim is to approximate a given cuspidal Hecke eigensystem by others for which the standard Galois representation has large image.
In the application to spin Galois representations \cite{GSp}, one needs a single approximation that controls the traces of \emph{all} powers of the spin Satake parameters at \emph{all} places outside a fixed finite set.
We obtain such congruences without assuming the existence of spin Galois representations.

If $[F:\Q]$ is even, $G$ has an inner form compact modulo center at infinity and split at every finite place.
Under condition \textup{(ST)} on the L-normalized datum, \cite[Theorem~A\textup{(i)}]{BC} gives a transfer to this inner form preserving the finite part.
Working on the quasi-split Hilbert--Siegel variety lets us treat arbitrary totally real fields without imposing stability on the initial cusp form.
The interior coherent cohomology of Boxer and Pilloni \cite{BoxerPilloni} allows us to start with any cohomological cusp form with Iwahori invariants above $\ell$.
We use all coherent degrees, including when the initial weight on the eigenvariety fails to be dominant.

\subsection*{Approximation at fixed level}
As in \cite{GSp}, we omit the superscript for the L-normalization and write
$\pi^{\Cnorm}\coloneqq\pi|\simil|^{-a_G}$, where $a_G\coloneqq n(n+1)/4$.
This convention applies also to $\sigma,\tau,\ldots$.
The representation contributing to coherent cohomology is $\pi^{\Cnorm}$.
The standard Satake parameter is unchanged by the twist, whereas the spin and spinor-norm parameters scale as in~\eqref{eq:normalization}.

Fix a factorizable tame level $K^\ell$ such that $K^\ell\prod_{v\mid\ell}G(\mathcal O_{F_v})$ is neat.
Let $S$ be a finite set containing the archimedean places, those above $\ell$, those above primes ramified in $F$, and those where $K^\ell$ is not hyperspecial.
Write $S'$ for the inverse image in $F$ of the places of $\Q$ below $S$.

Fix a finite extension $L/\Q_\ell$ containing the images of all embeddings $F\hookrightarrow\lql$.
We work with geometric points over $\lql$. For such a point $x$, write $k(x)\subset\lql$ for the residue field of its underlying closed point with the embedding determined by $x$.
It is finite over $L$.
Normalize $|\ell|_\ell=\ell^{-1}$.

The interior eigenvariety of Theorem~\ref{thm:BP-package} is the union
$E=\bigcup_{w\in{}^MW}E_w$. The strata are indexed by tuples of Kostant
representatives for the Siegel parabolic, one per real embedding.
Thus ${}^MW$ is the set of minimal representatives of $W_M\backslash W$. Each $E_w$ is the reduced support of the family
of analytic interior cohomology on the Bruhat stratum $w$
(\S\S\ref{subsec:weights} and~\ref{subsec:bruhat}).

For $x\in E(\lql)$, write $\psi_x$ for its spherical Hecke character away from $S$.
The algebra $\mathcal H^S_{\mathcal O}$ is generated over $\mathcal O_L$ by the characteristic functions of hyperspecial double cosets.
For two spherical characters and a positive integer $N$, write
\[
 \psi_1\equiv\psi_2\pmod{\ell^N}
 \quad\Longleftrightarrow\quad
 |\psi_1(h)-\psi_2(h)|_\ell\le\ell^{-N}
 \quad(h\in\mathcal H^S_{\mathcal O}).
\]
The bound extends by linearity to any finite extension of the coefficient ring.
In particular, it holds for the operators $h_{L,v}^{r,j}$ of~\eqref{eq:L-hecke-functions} giving the L-normalized traces of $j$th powers for $\std$, $\spin$ and $\cN$, for every $v\notin S$ and $j\ge1$.

A classical point $x=x_{\tau^{\Cnorm},\xi;\nu}\in Z$ records the spherical eigensystem of a cohomological cusp form $\tau^{\Cnorm}$, an accessible refinement $\xi$ at $\ell$, and the algebraic weight $\nu$ at which it occurs (see~\eqref{eq:classical-point-coordinate}).
Write $Z^{\mathrm{reg}}$ for the points of $Z$ with regular dominant weight, i.e., with strictly positive simple-coroot pairings at every embedding.
Restriction to the diagonal torus of the derived group gives the
\emph{derived weight}, which we view in $\prod_{y:F\hookrightarrow\R}\R^n$.

We say that a representation is \emph{strongly absolutely almost irreducible} if, on every open subgroup and after every finite coefficient extension, its semisimplification is irreducible or the sum of a line and an irreducible representation (Definition~\ref{def:strong-almost}).

\begin{thmx}[Coherent approximation]\label{thm:QS-main}
Let $x\in Z$ and $N\ge1$.
Prescribe finitely many proper affine hyperplanes in the derived weight space and lower bounds for the simple-coroot pairings of the weight shifted by $\rho$.
There is a point $z\in Z^{\mathrm{reg}}$ represented by $\sigma^{\Cnorm}$ with the following properties.

\QSPart{i} The cuspidal representation $\sigma^{\Cnorm}$ is cohomological with regular coefficient and satisfies $(\sigma_f^{\Cnorm,\ell})^{K^\ell}\ne0$.
It is unramified outside $S$, an irreducible unramified principal series at each $v\mid\ell$, and essentially discrete series at infinity.

\QSPart{ii} $\psi_z\equiv\psi_x\pmod{\ell^N}$.

\QSPart{iii} For every $v\mid\ell$, $(\rho^{\std}_{\sigma,\iota}|_{\Gamma_{F_v}})^{\ssimple}$ is strongly absolutely almost irreducible and has distinct labeled Hodge--Tate weights.

\QSPart{iv} The derived weight of $z$ avoids the prescribed hyperplanes and satisfies the prescribed bounds.
\end{thmx}

Avoiding the hyperplanes of \S\ref{subsec:HS-orthogonal} at one embedding above $\ell$ gives global strong absolute almost irreducibility and monodromy containing $\SO_{2n}$ by Theorem~\ref{thm:QS-main}(iii) and Corollary~\ref{cor:QS-large-monodromy}.

\begin{thmx}[Automorphic approximation]\label{thm:QS-automorphic}
Let $\pi^{\Cnorm}$ be a cohomological cuspidal representation of $G(\A_F)$ with $(\pi_f^{\Cnorm,\ell})^{K^\ell}\ne0$ and Iwahori invariants at every $v\mid\ell$.

\QSPart{i} There is a point $x\in Z$ with $\psi_x=\psi_{\pi^{\Cnorm}}$.

\QSPart{ii} For each $N\ge1$ there is a representation $\sigma^{\Cnorm}$ as in Theorem~\ref{thm:QS-main}(i) satisfying the following conditions.

\QSPart{a} $\psi_{\sigma^{\Cnorm}}\equiv\psi_{\pi^{\Cnorm}}\pmod{\ell^N}$.

\QSPart{b} The global representation $\rho^{\std}_{\sigma,\iota}$ is strongly absolutely almost irreducible.
After a finite enlargement of $L$ it is conjugate to a representation
\[
 \rho^{\std}_{\sigma,\iota}:\Gamma_{F,S'}\longrightarrow\SO_{2n+1}(L)
\]
for the split form.
Its algebraic monodromy over $\lql$ contains a subgroup isomorphic to $\SO_{2n}$.
\end{thmx}

Theorem~\ref{thm:QS-automorphic} imposes no parity condition on the parallel scalar weight $b$ of the coefficient.
The twist by $|\simil|^{b/2}$ serves only to pass to the unitary spectrum.
We undo it before reading off the finite Hecke action.

\subsection*{Changing the refinement}
We say that an eigensystem \emph{occurs on $w$} at weight $\eta$ if it occurs in the specialized analytic interior group~\eqref{eq:specialized-analytic-interior} in degree $\len(w)$.
Membership in the support of the family alone does not establish this (Remark~\ref{rem:interior-realized}).
Every point of $Z$ occurs on some stratum at an algebraic weight.

Let $\tau^{\Cnorm}$ be cuspidal with $(\tau_f^{\Cnorm,\ell})^{K^\ell}\ne0$ and essentially discrete series at infinity.
Suppose its infinitesimal character is $\nu_{\mathrm{alg}}+\rho$ with $\nu_{\mathrm{alg}}\in X^*(T^c)$ regular dominant.
Assume that each $\tau_v^{\Cnorm}$ for $v\mid\ell$ is an irreducible unramified principal series.
Fix an accessible refinement $\xi$. Every Weyl conjugate of $\xi$ is then accessible.

Write $\varsigma_v(\xi)$ for the slopes of $\nu_{\mathrm{alg}}\xi\delta_B^{-1/2}$
in the coordinates of \S\ref{subsec:weights}.
Write $\mathbf h_y$ for the derived coordinates of $\nu_{\mathrm{alg},y}+\rho$
in increasing order and put $H_v\coloneqq e_v^{-1}\sum_{y\in\Emb(v)}\mathbf h_y$,
where $\Emb(v)$ consists of the embeddings inducing $v$ and $e_v$ is the
ramification index (\S\ref{subsec:local-data}).
Neither definition requires occurrence on $E$ at $\nu_{\mathrm{alg}}$.

A tuple $w=(w_y)_y$ of Kostant representatives \emph{realizes} $\tau^{\Cnorm}$ if
\[
 H^{\len(w)}_{\mathrm{coh}}(\tau_\infty^{\Cnorm},\kappa_w)\ne0,
\]
where $\len(w)$ is the total length and $\kappa_w$ is given by~\eqref{eq:weight-shift}.
We call $w$ a \emph{coherent realization}.

For a simple reflection $s$ at $v\mid\ell$, we require a common sign $\varepsilon\in\{1,-1\}$ such that
\begin{equation}\label{eq:sign-intro}
 \len(w_y s)-\len(w_y)=\varepsilon
\end{equation}
for each $y$ inducing $v$ for which $w_y s$ is again a Kostant representative.
Lemma~\ref{lem:choose-ascent} supplies such a realization.
If $F_v=\Q_\ell$, every realization satisfies the condition.

For a bound $M_0\ge0$ on the absolute values of all the initial slopes $\varsigma_{v',j}(\xi)$, put
\[
 R\coloneqq nM_0\max_{v'\mid\ell} e_{v'}.
\]

\begin{thmx}[A simple reflection at fixed weight]\label{thm:QS-simple-reflection}
Suppose that
\[
 \langle\nu_{\mathrm{alg},y}+\rho,\alpha^\vee\rangle>R
 \quad\text{for every embedding $y$ and every simple root $\alpha$.}
\]
Replace $\xi_v$ by $s\xi_v$ and leave the other refinements unchanged.
The resulting eigensystem occurs at $\nu_{\mathrm{alg}}$ on every stratum $w$ realizing $\tau^{\Cnorm}$ and satisfying~\eqref{eq:sign-intro}.
The slopes at the corresponding point $x^s\in E_w$ satisfy
\begin{equation}\label{eq:same-weight-simple-transform}
 \varsigma_v(x^s)=s\varsigma_v(\xi)+H_v-sH_v,
 \qquad \varsigma_{v'}(x^s)=\varsigma_{v'}(\xi)\quad(v'\ne v).
\end{equation}
\end{thmx}

For example, the reflection $s_0$ in the first coordinate changes $\varsigma_{v,1}$ to $2H_{v,1}-\varsigma_{v,1}$.
Thus even when the initial slopes are bounded, the reflected slopes can grow with the weight.
The small-slope hypothesis of \cite[Prop.~6.9.7]{BoxerPilloni} need no longer hold.

In \cite[Rem.~6.9.9]{BoxerPilloni}, Boxer and Pilloni ask whether a coherent class of a representation tempered at infinity lifts to the interior eigenvariety for its archimedean chamber.
For the change by one simple reflection in Theorem~\ref{thm:QS-simple-reflection}, the depth and sign hypotheses give occurrence of the \emph{eigensystem} in the discrete-series case.
The theorem makes no assertion about lifting a prescribed class.
Compare the low-weight example \cite[Ex.~6.9.8]{BoxerPilloni} and, in the trianguline setting, \cite{BHS19}.

\subsection*{Proof strategy}
Our starting point is higher Coleman theory \cite{BoxerPilloni}, following the work of Andreatta--Iovita--Pilloni \cite{AIP15} and Pilloni \cite{Pil20}.
Two issues arise on the noncompact variety.
For $F\ne\Q$ the center of $\Res_{F/\Q}G$ fails the compactness hypothesis in Harris's comparison theorem.
In \S\ref{sec:BP-eigenvariety} we pass to the subgroup with rational similitude and recover the Hecke action.
In \S\ref{sec:eigenvariety-package} we compare with Hansen's overconvergent Betti cohomology to bound all integral spherical Hecke operators on one affinoid.

A classical eigenclass gives a stratum of the correct total degree, but the weight there can differ from the dominant one.
In \S\ref{sec:taibi-quasisplit} the interior slope bound of \cite[Thm.~6.10.1(1)]{BoxerPilloni} leaves at most two choices at each embedding after a simple reflection.
The common sign in~\eqref{eq:sign-intro} and the total degree force the desired choice.
We alternate this change of refinement with deformations to larger weights.
The stratum and the irreducible component may change, while the tame level and the congruence modulo $\ell^N$ remain fixed.

In \S\ref{sec:big-image} we reverse the Frobenius labels so that the weight terms cancel in the differences between Newton slopes and normalized Hodge sums.
The resulting signs allow us to apply Ta\"ibi's filtered-module argument \cite{TaibiEigenvarieties}.
For large monodromy we adapt \cite[Cor.~3.2.3]{TaibiEigenvarieties} and \cite[Prop.~7.6]{HS23}.
The exceptional hyperplanes are precisely the loci where two distinct roots, or a root and zero, take the same value on the labeled Hodge--Tate weights.

Among the approximation results, only Theorems~\ref{thm:QS-main}(iii) and~\ref{thm:QS-automorphic}(ii)(b) and Corollary~\ref{cor:QS-large-monodromy} use the transfer results of \S\ref{sec:orthogonality}, hence the weighted fundamental lemma \cite{HalleckDube}.
Theorems~\ref{thm:QS-main}(i),(ii),(iv), \ref{thm:QS-automorphic}(i),(ii)(a) and~\ref{thm:QS-simple-reflection} are independent of these inputs.

\subsection*{Acknowledgments}
We thank Vytautas Pa\v{s}k\=unas for discussions on the eigenvariety arguments.
A.K. was supported by the Dutch Research Council (NWO) through Vidi grant VI.Vidi.193.053.
S.W.S. is partially supported by NSF grant DMS-2401353 and NSF RTG grant DMS-2342225.

\section{Notation and conventions}\label{sec:notation}

\subsection{Fields and Hodge--Tate weights}
Write $\A_F$ for the adeles of $F$, $\Gamma_F\coloneqq\Gal(\overline F/F)$ and $\Gamma_{F,S}$ for its maximal quotient unramified outside $S$.
At a finite place $v$ let $\varpi_v$ be a uniformizer of $F_v$ and $q_v$ the residue cardinality.
We use $|\varpi_v|_v=q_v^{-1}$.
Local reciprocity sends $\varpi_v$ to geometric Frobenius $\Frob_v$.
Thus $\varepsilon_\ell(\Frob_v)=q_v^{-1}$ for $v\nmid\ell$, where $\varepsilon_\ell$ is the cyclotomic character.
We normalize $\val(\ell)=1$.

Let $K/\Q_\ell$ be finite with maximal unramified subfield $K_0$ and $f\coloneqq[K_0:\Q_\ell]$.
We take the finite coefficient field $L/\Q_\ell$ large enough to contain all images of $K$, enlarging it as needed.
For a de Rham $L$-representation $V$ of $\Gamma_K$, our labeled Hodge--Tate weights are the jumps of the decreasing filtration.
For $y:K\hookrightarrow L$ we list them as $k_{1,y}\ge\cdots\ge k_{\dim_L V,y}$, with
\begin{equation}
\label{eq:HT-convention}
 \#\{i:k_{i,y}=h\}
 =\dim_L\operatorname{gr}^{h}
       \bigl(D_{\mathrm{dR}}(V)
       \otimes_{K\otimes_{\Q_\ell}L,\,y\otimes1}L\bigr),
\end{equation}
where $y\otimes1$ sends $a\otimes b$ to $y(a)b$.
Both $D_{\mathrm{dR}}$ and $\Dcris$ are covariant.
Thus $\Q_\ell(1)$ has weight $-1$ and the linearized Frobenius $\varphi^f$ acts on its crystalline module by $\ell^{-f}$.

For a representation $r$ into an algebraic group over a field of characteristic zero, write $G_r$ for the Zariski closure of its image and $\mathfrak g_r\coloneqq\Lie G_r$.
We use ${}^\circ$ for the algebraic identity component and ${}^0$ for the identity component of a real Lie group.

\subsection{The group and its dual}\label{ss:global-gsp}
In a symplectic basis with antidiagonal pairings take the upper triangular Borel $B$ of $G$ and the diagonal torus $T$, with coordinates
\[
 (c,t_1,\ldots,t_n)\longmapsto
 \diag(t_1,\ldots,t_n,ct_n^{-1},\ldots,ct_1^{-1}),
 \qquad \simil(c,t)=c.
\]
The similitude $\simil$ sends $zI_{2n}$ to $z^2$.
Write $e_0,e_1,\ldots,e_n$ for the coordinate characters.
The weight $(k_0;k_1,\ldots,k_n)$ evaluates to $c^{k_0}\prod_i t_i^{k_i}$ and has scalar weight $2k_0+\sum_i k_i$.
The positive roots are $e_i-e_j$, $e_i+e_j-e_0$ for $i<j$, and $2e_i-e_0$, with half-sum
\begin{equation}\label{eq:rho}
 \rho=\left(-\frac{n(n+1)}4;n,n-1,\ldots,1\right).
\end{equation}

We use the split groups $\OO_m$ and $\SO_m$ for the form
\[
 q_m^{\mathrm{spt}}(x)\coloneqq\sum_{i=1}^{\lfloor m/2\rfloor}x_ix_{m+1-i}
      +\begin{cases}x_{(m+1)/2}^2,&m\text{ odd},\\0,&m\text{ even}.\end{cases}
\]
The dual group $\widehat G=\GSpin_{2n+1}$ fits into the exact sequence \cite[\S3]{KS-GSO}
\[
 1\longrightarrow\G_m\xrightarrow{\simil^\vee}\widehat G
 \xrightarrow{\pr}\SO_{2n+1}\longrightarrow1.
\]
Write $\spin$ for the spin representation of dimension $2^n$, $\std$ for $\pr$ followed by the defining representation, and $\cN$ for the Clifford norm with kernel $\Spin_{2n+1}$.
On $\simil^\vee(z)$ these act by $z$, $1$ and $z^2$, respectively.

\subsection{Automorphic normalization and ramification}\label{ss:normalization}
For an automorphic representation $\pi$ of $G(\A_F)$ put
\begin{equation}\label{eq:LC}
 a_G\coloneqq\frac{n(n+1)}4,\qquad
 \pi^{\Cnorm}\coloneqq\pi|\simil|^{-a_G},\qquad
 \omega=\omega^{\Cnorm}|\cdot|^{2a_G},
\end{equation}
where $\omega$ and $\omega^{\Cnorm}$ denote the central characters of $\pi$ and $\pi^{\Cnorm}$.
Let $G_\R\coloneqq(\Res_{F/\Q}G)_\R$ and take the standard maximal compact subgroup $K_\infty$ of $G_\R(\R)$, with $K_\infty^0=\prod_{y:F\hookrightarrow\R}U(n)$.
The maximal split central torus $A_{G_\R}$ of $G_\R$ is $Z(G_\R)$.
Since $-I_{2n}\in U(n)$ at each real place, we have
\[
 \widetilde K_\infty\coloneqq K_\infty^0 Z(G_\R)(\R)
 =K_\infty^0 A_{G_\R}(\R)^0,
\]
the group denoted by $K_{G_\R}^\dagger$ in \cite{GSp}.
We call $\pi$ \emph{L-cohomological} if $\pi^{\Cnorm}$ is cohomological, that is, if
\[
 H^i\bigl(\Lie G_\R(\C),\widetilde K_\infty;\pi^{\Cnorm}_\infty\otimes\Xi\bigr)\ne0
\]
for some $i$ and some irreducible algebraic coefficient $\Xi$ of $G_\R$.
Nonvanishing forces the central characters of $\pi^{\Cnorm}_\infty$ and $\Xi$ to cancel.

The scalar weights of $\Xi$ are parallel by Dirichlet's unit theorem.
Indeed, $\omega^{\Cnorm}_\infty$ is inverse to the scalar character of $\Xi$ and is trivial on a finite-index subgroup of the totally positive units.
Writing $b$ for the common weight, we have
\[
 \omega^{\Cnorm}_\infty((r_y)_y)=\prod_y r_y^{-b}
 \qquad(r_y>0).
\]
Thus $\pi^{\Cnorm}|\simil|^{b/2}$ has unitary central character by compactness of the norm-one idele class group.
If cuspidal, this twist is unitary.

\begin{definition}\label{def:regular}
A weight $\nu$ is \emph{regular dominant} if
$\langle\nu_y,\alpha^\vee\rangle>0$ for every embedding $y$ and every simple root $\alpha$, or equivalently if at each $y$
$\nu_{1,y}>\cdots>\nu_{n,y}>0$.
We call $\Xi$ \emph{regular} if its highest weight is regular dominant.
\end{definition}

At an unramified finite place $v$ let $c_v(\tau)\coloneqq\phi_{\tau_v}(\Frob_v)$ be the Satake class in $\widehat G(\C)$.
By the action of $\simil^\vee$ we have, up to conjugacy,
\begin{equation}\label{eq:normalization}
 \begin{aligned}
 \spin(c_v(\tau))&=q_v^{-a_G}\spin(c_v(\tau^{\Cnorm})),&
 \std(c_v(\tau))&=\std(c_v(\tau^{\Cnorm})),\\
 \cN(c_v(\tau))&=q_v^{-2a_G}\cN(c_v(\tau^{\Cnorm})).
 \end{aligned}
\end{equation}
Powers of $q_v$ are formed in $\R_{>0}$ and transported by $\iota$.
They are $\ell$-adic units for $v\nmid\ell$.

Let $\Sigma_{\mathrm{bad}}(\pi)$ consist of the places above rational primes ramified in $F$ or lying below a place of ramification of $\pi$ or $\omega$.
This set is unchanged by~\eqref{eq:LC}.

\section{Standard Galois representations and almost irreducibility}\label{sec:standard-galois}

\subsection{Transfer and orthogonality}\label{sec:orthogonality}
For the standard Galois representation, compare the symplectic case of \cite[\S\S5.1--5.2]{BC}.
We give an independent construction here to include the crystalline comparison needed in Proposition~\ref{prop:crystalline-data}.

We use Arthur's classification for $\Sp_{2n}$ \cite{ArthurBook}, completed in \cite{AGIKMS} apart from the weighted fundamental lemma, and Shin's weak transfer \cite{ShinWeak}.
For the role of the weighted fundamental lemma and its nonstandard variant in hypothesis \textup{(H1)} of \cite{ShinWeak}, see \cite[\S0.4]{AGIKMS} and \cite[Th\'eor\`eme~3.8]{WaldspurgerTwistedFL}.
Halleck-Dub\'e proves both Lie algebra statements in good positive characteristic \cite[Theorems~16.6 and~17.9]{HalleckDube}.
We use the change of characteristic in \cite{WaldspurgerCharChange} and the global argument of \cite[\S1.14]{HalleckDube}, which explains why large residue characteristic suffices for the stabilization in \cite[Chapter~X]{MoeglinWaldspurgerX}: the twisted weighted fundamental lemma stated in \cite[\S II.4.4]{MoeglinWaldspurgerI} is needed only outside a finite set of places.

Put $J\coloneqq\Sp_{2n}$ and $J_\R\coloneqq(\Res_{F/\Q}J)_\R$.
For a discrete automorphic representation $\sigma$ of $J(\A_F)$, write $\Pi\coloneqq\boxplus_i\Pi_i$ for its standard weak transfer, decomposed into cuspidal summands \cite[Cor.~2.5.3]{ShinWeak}.

\begin{proposition}\label{prop:standard-self-duality}
If $\sigma_\infty$ is cohomological for a regular algebraic coefficient of $J_\R$, then the $\Pi_i$ are unitary, self-dual and pairwise distinct.
\end{proposition}
\begin{proof}
By \cite[Thm.~1.5.2]{ArthurBook}, \cite[Thm.~2.5.1 and Cor.~2.5.3]{ShinWeak} and uniqueness of isobaric decomposition \cite[Thm.~4.4]{JS81}, the discrete parameter $\boxplus_k\mu_k\boxtimes S_{d_k}$ of $\sigma$ gives
\[
 \Pi\simeq\boxplus_k\ \boxplus_{j=0}^{d_k-1}\mu_k|\det|^{(d_k-1)/2-j}.
\]
Here the $\mu_k$ are unitary self-dual cuspidal representations and the pairs $(\mu_k,d_k)$ are distinct.
At a real place with coefficient of highest weight $(\lambda_1,\ldots,\lambda_n)$, the infinitesimal weights of $\Pi$ are $0$ and $\pm(\lambda_i+n+1-i)$.
Since $\lambda_1>\cdots>\lambda_n>0$, their gaps are at least two.
A block with $d_k>1$ would contribute two weights differing by one.
\end{proof}

At a finite place $v$ set
\[
 K_v\coloneqq G(\mathcal O_{F_v}),\qquad K_v^\flat\coloneqq J(\mathcal O_{F_v}).
\]
We must keep track of the hyperspecial subgroup when restricting from $G$ to $J$.
For an irreducible unitary $K_v$-spherical representation $\tau_v$ of $G(F_v)$, denote its $K_v^\flat$-spherical constituent by $\sigma_0(\tau_v)$.

\begin{lemma}\label{lem:hyperspecial-constituent}\leavevmode\par\nobreak
\QSPart{i} The restriction of $\tau_v$ to $J(F_v)$ is a finite direct sum of irreducible representations conjugate under $G(F_v)$.

\QSPart{ii} The constituent $\sigma_0(\tau_v)$ is unique and has Satake parameter $\pr(\phi_{\tau_v}(\Frob_v))$.

\QSPart{iii} If $v(\simil(g))$ is even, then $\sigma_0(\tau_v)\circ\operatorname{Int}(g)\simeq\sigma_0(\tau_v)$.
For any $g\in G(F_v)$ the conjugate is spherical for $g^{-1}K_v^\flat g$.
\end{lemma}
\begin{proof}
Part~(i) is \cite[Prop.~4.1.3]{LabesseSchwermer}.
Realize $\tau_v$ as a subquotient of the normalized unramified principal series induced from $\chi$.
Since $G(F_v)=B(F_v)J(F_v)$ and $\delta_B|_{T\cap J}=\delta_{B\cap J}$, restriction identifies that principal series with the normalized one on $J(F_v)$ induced from $\chi|_{(T\cap J)(F_v)}$.
The latter has a one-dimensional space of $K_v^\flat$-invariants.
Taking these invariants is exact, and $\tau_v^{K_v}\ne0$.
This proves uniqueness with multiplicity one.
Dualizing $T\cap J\hookrightarrow T$ gives the restriction of $\pr$ to the dual tori, proving~(ii).

For~(iii), write $\simil(g)=us^2$ with $u$ a unit.
Modulo $J(F_v)$ and scalars, $g$ is represented by $\diag(uI_n,I_n)$, which normalizes $K_v^\flat$.
Now apply~(ii).
The last assertion follows by conjugation.
\end{proof}

For the rest of this subsection let $\tau$ be cuspidal and L-cohomological with regular coefficient.
Write $\lambda_y$ for the highest weight at $y:F\hookrightarrow\R$ of the coefficient $\Xi$ for $\tau^{\Cnorm}$.
For $v\mid\ell$ let $F_{v,0}$ be the maximal unramified subfield of $F_v$ and $f_v\coloneqq[F_{v,0}:\Q_\ell]$.

\begin{theorem}[Arthur--Shin]\label{thm:standard-galois}
There is a continuous semisimple representation
\[
 \rho^{\std}_{\tau,\iota}:\Gamma_F\longrightarrow\GL_{2n+1}(\lql)
\]
with the following properties.

\QSPart{i} If $v\nmid\ell$ and $v\notin\Sigma_{\mathrm{bad}}(\tau)$, it is unramified at $v$ and
\[
 \rho^{\std}_{\tau,\iota}(\Frob_v)^{\ssimple}\sim\iota\,\std(c_v(\tau)).
\]

\QSPart{ii} It is self-dual with determinant one.

\QSPart{iii} It is de Rham at every $v\mid\ell$.
For every $y:F\hookrightarrow\R$ inducing $v$, the labeled Hodge--Tate weights at the extension of $\iota\circ y$ to $F_v$ are distinct and form the set
\begin{equation}\label{eq:std-labeled-HT}
 \{0\}\cup\{\,\pm(\lambda_{i,y}+n+1-i):1\le i\le n\,\}.
\end{equation}

\QSPart{iv} If $v\mid\ell$ and $\tau_v$ is unramified, the restriction to $\Gamma_{F_v}$ is crystalline.
For every $y_0:F_{v,0}\hookrightarrow\lql$ we have
\begin{equation}\label{eq:std-cris-polynomial}
 \det\!\left(X-\varphi^{f_v}\,\middle|\,
 \Dcris(\rho^{\std}_{\tau,\iota}|_{\Gamma_{F_v}})_{y_0}\right)
 =\iota\det\!\left(X-\std(c_v(\tau))\right).
\end{equation}
\end{theorem}
\begin{proof}
\emph{Restriction to $J$.}
The unitary twist $\tau^u\coloneqq\tau^{\Cnorm}|\simil|^{b/2}$ of \S\ref{ss:normalization} has the same restriction to $J(\A_F)$ as $\tau$ and the same projected Satake parameters by~\eqref{eq:normalization}.
By \cite[Thm.~1.1.1]{LabesseSchwermer} its restriction contains a cuspidal automorphic constituent $\tau^\flat$.

Every constituent at infinity is cohomological for $\Xi|_{J_\R}$.
Indeed, the center acts trivially on $\tau_\infty^{\Cnorm}\otimes\Xi$, so restriction identifies the relative cochain complex with that for $(\Lie J_\R(\C),K_\infty^0)$.
The tangent quotients coincide and the finite intersection with the center acts trivially.
Thus at least one constituent has nonzero cohomology.
Since $G_\R(\R)^+=Z(G_\R)(\R)^0J_\R(\R)$ and the center acts by a character, the other constituents are conjugate by component representatives in $K_\infty$.
These are products of $\diag(I_n,-I_n)$ at the real places.
They normalize $K_\infty^0$ and act on $\Xi$, so the cohomology is unchanged.
The derived highest weight is unchanged, so the constituents are C-algebraic and standard-regular \cite[Lemma~3.2.2]{ShinWeak}.

\smallskip\noindent\emph{Prescribing the spherical constituents.}
Fix a finite set $P$ of nonarchimedean places where $\tau$ is unramified.
We may arrange that $\tau^\flat$ is $K_v^\flat$-spherical simultaneously for $v\in P$.
Indeed, by Lemma~\ref{lem:hyperspecial-constituent} write
\[
 \tau_v^\flat\simeq\sigma_0(\tau_v^u)\circ\operatorname{Int}(g_v)
 \qquad(v\in P).
\]
Choose $s\in F^\times$ by weak approximation with $v(s)=v(\simil(g_v))$ for every $v\in P$ and put $\gamma\coloneqq\diag(sI_n,I_n)$.
Rational conjugation $f(h)\mapsto f(\gamma^{-1}h\gamma)$ realizes the cuspidal representation $\tau^\flat\circ\operatorname{Int}(\gamma^{-1})$.
At $v\in P$ the similitude of $g_v\gamma^{-1}$ is a unit, so part~(iii) of the lemma gives the assertion.
Our integral symplectic basis and that of \cite[\S2.1]{ShinWeak} are related by an integral isometry, so the hyperspecial subgroups agree under this identification.

\smallskip\noindent\emph{Transfer.}
For any such choice, Proposition~\ref{prop:standard-self-duality} verifies \textup{(H3)} of \cite{ShinWeak}.
By \cite[Prop.~3.2.4 and Thm.~3.2.7]{ShinWeak} we obtain a semisimple representation $R$ with the claimed self-duality, determinant and de Rham properties.
The standard infinitesimal weights give~\eqref{eq:std-labeled-HT} by \cite[Prop.~3.2.4(ii)]{ShinWeak}.
The sign convention does not affect this symmetric list.

All choices give isomorphic $R$ by Chebotarev and Brauer--Nesbitt, since the spherical parameters agree almost everywhere by Lemma~\ref{lem:hyperspecial-constituent}(ii).
For a place in~(i), take $P$ to be the entire fiber over its rational prime.
All places in this fiber are unramified for $\tau$, so we may exclude the entire fiber from the exceptional set in \cite[Prop.~3.2.4(i)]{ShinWeak}.
This proves~(i) for $\rho^{\std}_{\tau,\iota}\coloneqq R$.

\smallskip\noindent\emph{Crystalline comparison.}
For~(iv), take $P=\{v\}$.
The standard transfer $\Pi\coloneqq\boxplus_i\Pi_i$ is independent of the choice by \cite[Thm.~4.4]{JS81}.
Apply \cite[Cor.~2.5.3]{ShinWeak} with the archimedean and nonspherical places as exceptional set.
Thus $\Pi_v$ is unramified with Satake parameter $\std(c_v(\tau))$, and all $\Pi_{i,v}$ are unramified.

For a block of degree $m_i$ put $\Pi_i^{\Cnorm}\coloneqq\Pi_i|\det|^{(m_i-1)/2}$,
denoted by $\Pi_i^{\mathrm{alg}}$ in \cite[\S5.2]{BC}.
The integral, distinct infinitesimal weights of $\Pi_i$ make this twist regular C-algebraic, hence cohomological by \cite[Lemme~3.14]{Clozel}.
The polarization character $\mu_i\coloneqq|\cdot|^{m_i-1}$ is trivial on $-1$ at every real place.
The construction in \cite[proofs of Props.~3.1.11 and~3.2.4]{ShinWeak} gives $R=\bigoplus_i r_i$, where $r_i$ is attached to $\Pi_i^{\Cnorm}$.
By \cite[Thm.~4.2(c)]{CH13}, each $r_i$ is crystalline at $v$ and its Frobenius polynomial is that of
$\Pi_{i,v}^{\Cnorm}|\det|^{(1-m_i)/2}=\Pi_{i,v}$.
Multiplying these polynomials gives~\eqref{eq:std-cris-polynomial}.
\end{proof}

\begin{corollary}[Orthogonality]\label{cor:orthogonal-standard}
If $S$ contains the archimedean places, the places above $\ell$ and $\Sigma_{\mathrm{bad}}(\tau)$, then $\rho^{\std}_{\tau,\iota}$ is conjugate to a homomorphism $\Gamma_{F,S}\to\SO_{2n+1}(\lql)$ for the split form $q_{2n+1}^{\mathrm{spt}}$.
\end{corollary}
\begin{proof}
We recall the sign argument in \cite[\S3.3]{ShinWeak}, since self-duality and determinant one alone would allow symplectic summands.
The self-duality of $\Pi_i$ gives
\[
 (\Pi_i^{\Cnorm})^\vee\simeq\Pi_i^{\Cnorm}\otimes(\eta_i\circ\det),
 \qquad \eta_i\coloneqq\mu_i^{-1}=|\cdot|^{1-m_i}.
\]
We have $\eta_{i,\ell}=\varepsilon_\ell^{1-m_i}$ and $r_i^\vee\simeq r_i\otimes\varepsilon_\ell^{m_i-1}\eta_{i,\ell}=r_i$.
For complex conjugation $c$ we have $\eta_{i,\ell}(c)=(-1)^{1-m_i}$.
By \cite[Cor.~1.3]{BC11}, a self-dual irreducible constituent could be symplectic only for even $m_i$ and $\eta_{i,\ell}(c)=1$.
This is impossible, so each self-dual constituent admits an invariant symmetric form.
Pair the non-self-dual constituents with their duals using the hyperbolic form.
The resulting invariant symmetric form is split over $\lql$.
Now apply Theorem~\ref{thm:standard-galois}(i),(ii).
\end{proof}

\subsection{Coefficient fields and restriction}\label{sec:almost-irreducibility}

\begin{lemma}\label{lem:compact-field}
Every compact subgroup of $\GL_m(\lql)$ is contained in $\GL_m(L')$ for some finite extension $L'/\Q_\ell$.
\end{lemma}
\begin{proof}
Intersect the subgroup with $\GL_m(L')$ for the countably many such fields in $\lql$.
These closed subgroups cover it, so by Baire's theorem one is open, hence of finite index.
Adjoin the entries of finitely many coset representatives.
\end{proof}

In particular, we may work over finite coefficient fields for the representations of Theorem~\ref{thm:standard-galois} and their local constituents.

Let $\Gamma$ be profinite and $\rho:\Gamma\to\GL_L(V)$ a continuous representation, where $L$ is a finite extension of $\Q_\ell$ or $L=\lql$.

\begin{definition}\label{def:strong-almost}
We call $\rho$ \emph{strongly absolutely almost irreducible} if for every open subgroup $\Gamma'\subset\Gamma$ and every finite extension $L'/L$,
\[
 \bigl((V\otimes_L L')|_{\Gamma'}\bigr)^{\ssimple}
\]
is irreducible or the direct sum of a line and an irreducible representation.
\end{definition}

\section{Coherent cohomology and accessible refinements}
\label{sec:BP-eigenvariety}

We start with a cohomological cusp form and a choice of refinement at
each $v\mid\ell$. The aim is to realize the resulting eigensystem in
the specialization of interior analytic cohomology. We will need the
degree of the stratum on which it occurs, even when the refinement
has large slope.

We use the plus theory of \cite{BoxerPilloni} with $K^\ell$ and $S$ as in \S\ref{s:intro}.
Take $\pi^{\Cnorm}$ as in Theorem~\ref{thm:QS-automorphic}, with classical Hecke action in C-normalization.
At $v\notin S$ the level is conjugate to $G(\mathcal O_{F_v})$ and contains the scalar units, so both $\pi_v^{\Cnorm}$ and its central character are unramified.

Choose the Hodge cocharacter $\mu$ dominant for the upper-triangular
Borel $B=TN$, so $P_\mu$ is the upper Siegel parabolic. At $\ell$
we use the level
\[
 K_{\ell,m,0}^{\mathrm{BP}}\coloneqq
 \prod_{v\mid\ell}K_{v,m}^{\mathrm{BP}}
\]
of \cite[\S3.5.1]{BoxerPilloni}. We suppress $m$ and write
$K_\ell^{\mathrm{BP}}$ for $m$ sufficiently large. Increasing $m$
does not change the finite-slope complexes in classical or algebraic
overconvergent cohomology \cite[Cor.~4.2.16(1), Thm.~5.4.14]{BoxerPilloni},
or the locally analytic finite-slope cohomology once the radius of
analyticity is fixed \cite[Thm.~6.4.10]{BoxerPilloni}.

\subsection{Tori, weights, and finite-slope characters}
\label{subsec:weights}

Via $\iota$ we identify the real and $\ell$-adic embeddings of $F$.
Write $\Emb(v)$ for the embeddings inducing $v\mid\ell$.
We keep the ground field $L$ of \S\ref{s:intro}, allowing finite scalar extensions for individual points and charts. Put $G_{\Q}\coloneqq\Res_{F/\Q}G$, and similarly
for $T_{\Q}$ and $B_{\Q}$.

The largest $\Q$-subtorus $Z_s$ of $Z(G_{\Q})$ that splits over $\R$ and contains
no nontrivial $\Q$-split subtorus is the norm-one torus
\cite[Rem.~4.1.2]{BoxerPilloni}. Thus
\[
 Z_s=\ker\!\left(\Nm_{F/\Q}\colon
       \Res_{F/\Q}\G_m\to\G_m\right),
 \qquad T^c\coloneqq T_{\Q}/Z_s.
\]
In particular $\dim T^c=n[F:\Q]+1$. In the coordinates of
\S\ref{ss:global-gsp}, a weight $(k_{i,y})$ belongs to
$X^*(T^c)$ precisely when its scalar weight
$2k_{0,y}+\sum_{i=1}^n k_{i,y}$ is independent of $y$.

Let $M$ be the Levi of the Siegel parabolic $P_\mu$ containing $T_{\Q}$.
Write $W$ and $W_{M}$ for the absolute Weyl groups of
$G_{\Q}$ and $M$, $w_0$ and $w_{0,M}$ for their
longest elements, and ${}^{M}W$ for the minimal representatives
of $W_M\backslash W$. Decompose the positive roots as
$\Phi^+=\Phi_M^+\sqcup\Phi_{\mathrm{nc}}^+$ according as they lie in
$M$ or outside it. Write $\rho_M$ and $\rho_{\mathrm{nc}}$ for the
respective half-sums, so $\rho=\rho_M+\rho_{\mathrm{nc}}$ is given by
\eqref{eq:rho} at each embedding. With $\len(w)$ denoting length, put
\[
 d_0\coloneqq\frac{n(n+1)}2,\qquad
 d\coloneqq d_0[F:\Q]=\len(w_0)-\len(w_{0,M}),\qquad
 c(w)\coloneqq w_{0,M}ww_0.
\]
On the stratum $w\in{}^{M}W$, the coherent weight $\kappa_w$
and the algebraic part $\nu_{\mathrm{alg}}$ of the weight on the
eigenvariety are related by
\begin{equation}
 \begin{aligned}
 \kappa_w&\coloneqq-w_{0,M}w(\nu_{\mathrm{alg}}+\rho)-\rho,\\
 \nu_{\mathrm{alg}}&=-w^{-1}w_{0,M}(\kappa_w+\rho)-\rho.
 \end{aligned}
\label{eq:weight-shift}
\end{equation}
For dominant $\nu_{\mathrm{alg}}\in X^*(T_{\Q})$ put
$\lambda_\Xi\coloneqq-w_0\nu_{\mathrm{alg}}$.

\begin{lemma}[Weyl involution and coherent weights]\label{lem:weyl-kappa}\leavevmode\par\nobreak
\QSPart{i} The central element $w_0$ acts by $-1$ on the derived weight
space and trivially on the center. The involution $c$ preserves
${}^{M}W$, with $\len(c(w))=d-\len(w)$ there.
On each factor, $\len(c(w_y))=d_0-\len(w_y)$ and
$c(w_y s)=c(w_y)s$ for every simple reflection $s$.

\QSPart{ii} For dominant $\nu_{\mathrm{alg}}$ and $w\in{}^{M}W$,
\[
 \begin{aligned}
 \kappa_w&=c(w)(\lambda_\Xi+\rho)-\rho\in X^*(T_{\Q})^{M,+},\\
 \kappa_w|_{Z(G_{\Q})}&=\lambda_\Xi|_{Z(G_{\Q})}=-\nu_{\mathrm{alg}}|_{Z(G_{\Q})}.
 \end{aligned}
\]
In particular, $\kappa_w$ descends to $T^c$ if and only if
$\nu_{\mathrm{alg}}$ does.
\end{lemma}
\begin{proof}
In type $C_n$, $w_0$ changes all derived signs, so it is central
and $w_0\rho=-\rho$. For $w\in{}^{M}W$,
$w^{-1}\Phi_{M}^+\subset\Phi^+$, whence
$c(w)^{-1}\Phi_{M}^+\subset\Phi^+$. Length additivity gives
\[
 \len(c(w))=\len(w_0)-\len(w_{0,M}w)=d-\len(w),
\]
also factor by factor. This proves (i).

Substitution gives the formula in (ii). The difference
$c(w)\rho-\rho$ lies in the root lattice, proving integrality and
the assertion on the center. By minimality of $c(w)$, the pairings
of $c(w)(\lambda_\Xi+\rho)$ with simple coroots of $M$ are
positive integers. Subtracting $\rho$ leaves them nonnegative.
\end{proof}

Put
\[
 T_\ell\coloneqq\prod_{v\mid\ell}T(F_v),\qquad
 T_\ell^0\coloneqq\prod_{v\mid\ell}T(\mathcal O_{F_v}).
\]
Write $(T_\ell^c)^0$ for the image of $T_\ell^0$ in $T^c(\Q_\ell)$
and $T_{\mathrm{BP}}^0\coloneqq T^c(\mathbb Z_\ell)$ for the maximal compact subgroup of $T^c(\Q_\ell)$ used in \cite[\S6.9]{BoxerPilloni}.
In the coordinates
\[
 \bigl(c/t_1^2,t_2/t_1,\ldots,t_n/t_1,\Nm_{F/\Q}(t_1)\bigr)
\]
on $T^c$, only the last coordinate restricts the image on units.
The local norm groups are open, so $(T_\ell^c)^0$ has finite index
in $T_{\mathrm{BP}}^0$, possibly greater than one at ramified primes.

We use the rigid character spaces
\[
\begin{aligned}
 \mathcal W&\coloneqq\Hom_{\mathrm{cont}}
       (T_{\mathrm{BP}}^0,\G_m^{\mathrm{rig}}),\\
 \mathcal T&\coloneqq
 \mathcal W\times_{\Hom_{\mathrm{cont}}(T_\ell^0,\G_m^{\mathrm{rig}})}
       \Hom_{\mathrm{cont}}(T_\ell,\G_m^{\mathrm{rig}}).
\end{aligned}
\]
Thus a point $(\omega_{\mathrm{BP}},\nu_{\mathrm{BP}})$ consists of a
weight and a torus character agreeing on $T_\ell^0$ by pullback.
Restriction of characters from $T_{\mathrm{BP}}^0$ to $(T_\ell^c)^0$
is a finite \'etale surjection. We retain both coordinates since
$\nu_{\mathrm{BP}}$ alone need not determine the weight at ramified
primes.

For $v\mid\ell$, put
\[
 \delta_{B_v}(t)\coloneqq\prod_{\alpha>0}|\alpha(t)|_v,
 \qquad
 T_{v,\mathrm{BP}}^+\coloneqq
 \{t\in T(F_v):v_\ell(\alpha(t))\ge0\text{ for all }\alpha>0\}.
\]
Write $T_\ell^+\coloneqq\prod_{v\mid\ell}T_{v,\mathrm{BP}}^+$,
$T_\ell^-\coloneqq(T_\ell^+)^{-1}$ and
$\delta_B\coloneqq\prod_{v\mid\ell}\delta_{B_v}$.
For a locally algebraic point with algebraic part
$\nu_{\mathrm{alg}}\in X^*(T^c)$, the smooth character is
\begin{equation}
 \lambda_{\mathrm{BP}}^{\mathrm{sm}}
 \coloneqq\nu_{\mathrm{BP}}/\nu_{\mathrm{alg}}.
\label{eq:smooth-character}
\end{equation}
Boxer--Pilloni use the smooth quotient in their classicality test
and the full character $\nu_{\mathrm{BP}}$ in their nonnegativity
bound \cite[Thm.~6.10.1(1)]{BoxerPilloni}.

We say that the point has \emph{algebraic weight} if
$\omega_{\mathrm{BP}}=\nu_{\mathrm{alg}}|_{T_{\mathrm{BP}}^0}$.
This implies $\lambda_{\mathrm{BP}}^{\mathrm{sm}}|_{T_\ell^0}=1$.

\smallskip\noindent\emph{Slope coordinates.}
For $v\mid\ell$ let $e_v,f_v$ denote the absolute ramification index and residue degree of $F_v$.
Let $u_{v,i}\in T(F_v)$ have $t_i=\varpi_v$ and all other coordinates, including $c$, equal to $1$.
We number the derived directions in reverse order so that later the Hodge--Tate weights increase with the index in the partial sums of \S\ref{subsec:filtered-module}.
For $1\le j\le n$ define the analytic units and their slopes by
\[
 \Phi_{v,j}\coloneqq\nu_{\mathrm{BP}}(u_{v,n+1-j}),\qquad
 \varsigma_{v,j}\coloneqq\val(\Phi_{v,j}).
\]
Write $\varsigma_v\coloneqq(\varsigma_{v,1},\ldots,\varsigma_{v,n})$
and $\varsigma\coloneqq(\varsigma_v)_{v\mid\ell}$.
Extend the indices to $I_n\coloneqq\{-n,\ldots,n\}$ by
$\Phi_{v,0}\coloneqq1$ and $\Phi_{v,-j}\coloneqq\Phi_{v,j}^{-1}$,
so $\varsigma_{v,0}=0$ and $\varsigma_{v,-j}=-\varsigma_{v,j}$.

For an algebraic weight $\nu$ let $\nu_y^{\mathrm{der}}$ be its
derived part at $y$ in this order. Its valuation vector $P(\nu)$ has components
\[
 P(\nu)_v\coloneqq\frac1{e_v}\sum_{y\in\Emb(v)}\nu_y^{\mathrm{der}}
\]
since $\val(y(\varpi_v))=1/e_v$.
We extend $P$ by linearity to real weights.

\subsection{Accessible refinements and the Jacquet module}
\label{subsec:native-level}

Fix $v\mid\ell$ and write $N_v,\bar N_v$ for the upper and lower
unipotent radicals. We denote their congruence subgroups by the
corresponding ideals. For the split model of
\cite[\S3.5.1]{BoxerPilloni} obtained by separating the embeddings
over a splitting field, the Iwahori factorization is
\begin{equation}
 K_{v,m}^{\mathrm{BP}}
 =\bar N_v(\ell^m\mathcal O_{F_v})T(\mathcal O_{F_v})
      N_v(\mathcal O_{F_v}).
\label{eq:native-factorization}
\end{equation}
Indeed, the condition on each negative root coordinate over the splitting
field is $v_\ell(x)\ge m$. Over $F_v$ this means
$x\in\varpi_v^{me_v}\mathcal O_{F_v}$, with $e_v$ the absolute
ramification index. Thus $K_{v,m}^{\mathrm{BP}}\subset I_v$ for
$m\ge1$, where $I_v$ is the Iwahori reducing to $B_v$.

For a smooth admissible representation $V$ of $G(F_v)$ over
$\lql$, let $V_{N_v}$ be its unnormalized
Jacquet module. The superscript $+,\mathrm{fs}$ denotes the summand
where all the positive torus operators are invertible.

\begin{definition}\label{def:upper-accessible}
An \emph{upper-Borel accessible refinement} of an irreducible $V$
is an unramified character $\xi_v$ of $T(F_v)$ occurring in the
semisimplification of $\delta_{B_v}^{-1/2}V_{N_v}$.
\end{definition}

\begin{lemma}[Finite slope and the Jacquet module]\label{lem:native-Jacquet}
Projection induces an isomorphism
\begin{equation}
 \bigl(V^{K_{v,m}^{\mathrm{BP}}}\bigr)^{+,\mathrm{fs}}
       \xrightarrow{\ \sim\ }(V_{N_v})^{T(\mathcal O_{F_v})}.
\label{eq:native-Jacquet}
\end{equation}
For $t\in T_{v,\mathrm{BP}}^+$ it transports the unnormalized
double coset as follows.
\begin{equation}
 [K_{v,m}^{\mathrm{BP}}tK_{v,m}^{\mathrm{BP}}]
          \longmapsto\delta_{B_v}(t)^{-1}t.
\label{eq:raw-double-coset}
\end{equation}
Hence the smooth eigencharacter attached to $\xi_v$ is
\begin{equation}
 \lambda_{\mathrm{BP},v}^{\mathrm{sm}}(t)
                    =\xi_v(t)\delta_{B_v}(t)^{-1/2}.
\label{eq:raw-refinement}
\end{equation}
\end{lemma}
\begin{proof}
For the vector-space isomorphism see \cite[Prop.~4.3.1]{BoxerPilloni}.
To check the normalization, write $K\coloneqq K_{v,m}^{\mathrm{BP}}$
and $N_0\coloneqq N_v(\mathcal O_{F_v})$.
Since $tN_0t^{-1}\subset N_0$ and $t$ expands the opposite unipotent
subgroup, \eqref{eq:native-factorization} gives
\[
 KtK=\coprod_{u\in N_0/tN_0t^{-1}}utK,\qquad
 [N_0:tN_0t^{-1}]=\delta_{B_v}(t)^{-1}.
\]
The index follows by change of Haar measure. Each summand projects to
the action of $t$ on $V_{N_v}$, proving \eqref{eq:raw-double-coset}.
Thus the averaged operator corresponds to $t$ itself. On a constituent
of character $\xi_v\delta_{B_v}^{1/2}$ the unnormalized operator has
eigenvalue \eqref{eq:raw-refinement} in the convention of \cite[\S4.2.11]{BoxerPilloni}.
Compare \cite[Rem.~5.10.19]{BoxerPilloni} in the unramified case.
Since the operators commute, the corresponding
generalized eigenspace contains a common eigenvector.
\end{proof}

\begin{proposition}\label{prop:accessible-refinements}
Every irreducible Iwahori-spherical $V$ admits an accessible refinement.
Each such refinement occurs at every level \eqref{eq:native-factorization}.
For an irreducible unramified principal series
$\operatorname{Ind}_{B_v}^{G(F_v)}(\xi_v\delta_{B_v}^{1/2})$
with unnormalized induction, the refinements form the Weyl orbit of
$\xi_v$.
\end{proposition}
\begin{proof}
By \cite[Prop.~2.4]{Cas80}, projection identifies $V^{I_v}$
with $(V_{N_v})^{T(\mathcal O_{F_v})}$. Any character occurring
there gives a refinement after division by $\delta_{B_v}^{1/2}$,
and Lemma~\ref{lem:native-Jacquet} realizes it.
For principal series the assertion follows from the geometric lemma.
\end{proof}

Since the positive monoid generates $T(F_v)/T(\mathcal O_{F_v})$,
each finite-slope character extends uniquely to this group.

\subsection{Interior coherent cohomology and Hecke operators}
\label{subsec:interior-cohomology}

Let $(G_{\Q},X)$ be the Hilbert--Siegel datum of
\cite[Ex.~4.0.2]{BoxerPilloni}. For any neat compact open $K\subset G_{\Q}(\A_f)$
choose a smooth projective toroidal compactification
$\operatorname{Sh}^{\mathrm{tor}}_{K,\Sigma}$ with reduced normal-crossing
boundary $D$. For $\kappa\in X^*(T^c)^{M,+}$, let $V_\kappa$
be the irreducible $M$-representation of highest weight $\kappa$
and $\mathcal V_\kappa$ the canonical extension of its automorphic
vector bundle. Write
\[
 H^q(K,\kappa)\coloneqq\operatorname{im}\left(
 H^q(\operatorname{Sh}^{\mathrm{tor}}_{K,\Sigma},\mathcal V_\kappa(-D))
 \longrightarrow
 H^q(\operatorname{Sh}^{\mathrm{tor}}_{K,\Sigma},\mathcal V_\kappa)\right).
\]
This group is independent of $\Sigma$ \cite[Thm.~4.1.8]{BoxerPilloni}.
For the comparison over $\C$, take a base point with stabilizer
$\widetilde K_\infty$ as in \S\ref{ss:normalization}. Write
$\mathfrak g_\infty\coloneqq\Lie G_{\R}(\C)$ and
$\mathfrak p_\infty\coloneqq\Lie\bar P_\infty$, where $\bar P_\infty$
is the antiholomorphic parabolic. Put
\[
 H^q_{\mathrm{coh}}(\sigma_\infty^{\Cnorm},\kappa)\coloneqq
 H^q(\mathfrak p_\infty,\widetilde K_\infty;
          \sigma_\infty^{\Cnorm}\otimes V_\kappa).
\]

\smallskip\noindent\emph{Reduction to a group with split connected center.}
Harris's comparison \cite[\S1.1, Thm.~2.7]{Har90} assumes that the
real points of the center modulo those of its maximal $\Q$-split
subtorus are compact. The same restriction occurs in
\cite[\S1.1, $(\dagger)$]{Su24}. For $G_{\Q}$, the identity
component of this quotient is
$(\R_{>0})^{[F:\Q]-1}$. We apply Harris's theorem
on finite covers of the connected components, using
\[
 G^*\coloneqq\{g\in G_{\Q}:
       \simil(g)\in\G_m\subset\Res_{F/\Q}\G_m\}.
\]

Let $\mathscr D\subset X$ be the component of the chosen base point $h$
and put $X^*\coloneqq G^*(\R)\cdot h$. For $a\in G(\A_{F,f})$ set
\[
\begin{aligned}
 K^*&\coloneqq aKa^{-1}\cap G^*(\A_f),&
 \Gamma_a&\coloneqq G(F)_+\cap aKa^{-1},\\
 Z_a&\coloneqq\Gamma_a\cap Z(G_{\Q})(\Q),&
 \Gamma_{a,\mathrm{der}}&\coloneqq\Gamma_a\cap\Sp_{2n}(F),\\
 \Gamma_a^0&\coloneqq\{\gamma\in\Gamma_a:
           \simil(\gamma)\in\simil(Z_a)\},&
 \Delta_a&\coloneqq\Gamma_a/\Gamma_a^0.
\end{aligned}
\]
The subscript $+$ denotes the stabilizer of $\mathscr D$.
The component $X_a\coloneqq\Gamma_a\backslash\mathscr D$ of
$\operatorname{Sh}_K(\C)$ is covered by
$Y_a\coloneqq\Gamma_{a,\mathrm{der}}\backslash\mathscr D$.
Every component occurs this way since weak approximation gives elements
of $F^\times$ with arbitrary signs as similitudes.

\begin{lemma}[Descent to $G^*$]\label{lem:central-descent-Gstar}\leavevmode\par\nobreak
\QSPart{i} $Z_a\subset Z_s(\Q)$ acts trivially on $V_\kappa$, and
\begin{equation}
       \Gamma_a^0=Z_a\,\Gamma_{a,\mathrm{der}}.
\label{eq:central-arithmetic-cover}
\end{equation}
The map $Y_a\to X_a$ is finite \'etale Galois with group $\Delta_a$.

\QSPart{ii} $(G^*,X^*)$ is a Shimura datum satisfying Harris's hypothesis
on the center, and $Y_a$ is a connected component of
$\operatorname{Sh}_{K^*}(G^*,X^*)(\C)$.

\QSPart{iii} Pullback identifies the canonical, subcanonical and interior
cohomology of $X_a$ with the respective $\Delta_a$-invariants for
$Y_a$, with coefficients obtained by restricting $V_\kappa$.
\end{lemma}
\begin{proof}
\textup{(i)} By compactness at the finite places,
$\simil(\Gamma_a)\subset\mathcal O_F^{\times,+}$ and
$Z_a\subset\mathcal O_F^\times$ under $uI_{2n}\mapsto u$.
For $uI_{2n}\in Z_a$ the norm $\Nm_{F/\Q}(u)=\pm1$
belongs to the group generated by its eigenvalues in the restriction
of scalars of the defining representation. Neatness forces this norm
to be $1$. Thus $Z_a\subset Z_s(\Q)$, proving the assertion
on $V_\kappa$.

Since $K$ is open, $Z_a$ has finite index in $\mathcal O_F^\times$.
Its squares have finite index in $\mathcal O_F^{\times,+}$ by
Dirichlet's unit theorem. Hence $\Delta_a$ is finite. Dividing by
a scalar with the same similitude proves \eqref{eq:central-arithmetic-cover},
so $\Gamma_a^0\backslash\mathscr D=Y_a$.
The stabilizer of a point of $\mathscr D$ in $\Gamma_a$ is precisely
$Z_a$. Indeed its adjoint image is discrete and contained in a compact
group, hence finite and therefore trivial by neatness. This gives the
asserted free action and quotient.

\QSPart{ii} The exact sequence
\[
 1\longrightarrow\Res_{F/\Q}\Sp_{2n}\longrightarrow G^*
 \xrightarrow{\simil}\G_m\longrightarrow 1
\]
exhibits $G^*$ as connected reductive with the same derived and
adjoint groups as $G_{\Q}$. The center consists over
$\overline{\Q}$ of scalar tuples $(z_y I_{2n})_y$
with $z_y^2$ independent of $y$. Thus its identity component
is the diagonal $\G_m$ and the real quotient is finite.

Each factor of $h(z)$ has similitude $z\bar z$. Hence $h$ factors
through $G^*_{\R}$ and its weight cocharacter is rational.
The Shimura axioms follow from those for $G_{\Q}$ on the common
adjoint group. The orbit $X^*=\mathscr D\sqcup\overline{\mathscr D}$
has two components, interchanged by simultaneous similitude $-1$.
Finally the similitude on $G^*(\Q)_+\cap K^*$ belongs to
$\Q_{>0}\cap\widehat{\mathbb Z}^{\times}=\{1\}$.
Thus $G^*(\Q)_+\cap K^*=\Gamma_{a,\mathrm{der}}$, as required.

\QSPart{iii} Normalize $X_a^{\mathrm{tor}}$ in
$Y_a$, obtaining $f:Y_a^{\mathrm{tor}}\to X_a^{\mathrm{tor}}$.
The same cones at the cusps, with the lattices for the subgroup,
give this finite toroidal map. Let
$r:\widetilde Y_a^{\mathrm{tor}}\to Y_a^{\mathrm{tor}}$ be an
equivariant smooth toroidal refinement. Denote the reduced boundaries
by $D_X,D_Y,D_{\widetilde Y}$. By (i), $Z_a$ acts trivially on
$V_\kappa$, so the action on the bundle over $Y_a$ factors through
$\Delta_a$. Functoriality of canonical extensions \cite[\S4.3]{Har89}, \cite[Def.-Prop.~1.3.5(i)]{HZ01}
identifies the bundle on $\widetilde Y_a^{\mathrm{tor}}$ equivariantly
with $r^*f^*\mathcal V_\kappa$.

On the toroidal charts one has
\[
 Rr_*\mathcal O_{\widetilde Y_a^{\mathrm{tor}}}
      =\mathcal O_{Y_a^{\mathrm{tor}}},\qquad
 Rr_*\mathcal O_{\widetilde Y_a^{\mathrm{tor}}}(-D_{\widetilde Y})
      =\mathcal O_{Y_a^{\mathrm{tor}}}(-D_Y).
\]
The first equality uses rationality of toric singularities.
For the second, a monomial vanishes on the reduced boundary precisely
when its exponent is strictly positive on every ray, a condition
unchanged by subdivision. Locally over $Y_a^{\mathrm{tor}}$,
a volume form on the smooth base times a toric logarithmic volume
form identifies the boundary ideal upstairs with the canonical sheaf.
Thus the higher direct images vanish by Grauert--Riemenschneider.

As $f$ is the finite quotient by $\Delta_a$,
\[
 (f_*\mathcal O_{Y_a^{\mathrm{tor}}})^{\Delta_a}
      =\mathcal O_{X_a^{\mathrm{tor}}},\qquad
 (f_*\mathcal O_{Y_a^{\mathrm{tor}}}(-D_Y))^{\Delta_a}
      =\mathcal O_{X_a^{\mathrm{tor}}}(-D_X).
\]
Indeed a function downstairs vanishes on $D_X$ exactly when its
pullback vanishes on $D_Y=f^{-1}(D_X)_{\mathrm{red}}$.
The projection formula and exactness of invariants in characteristic
zero give the two cohomological comparisons compatibly with the map
between them, hence also the comparison on images.
\end{proof}

\smallskip\noindent\emph{The automorphic spectrum.}
Let $b$ be the parallel scalar weight of $\kappa$.
For an automorphic representation $\sigma^{\Cnorm}$ with archimedean central character inverse
to that of $V_\kappa$, let $m_{\mathrm{disc}}(\sigma^{\Cnorm})$
denote the multiplicity space of $\sigma^{\Cnorm}|\simil|^{b/2}$
in the unitary discrete spectrum modulo the center. Put
\[
 \mathcal D^q(K,\kappa)\coloneqq
 \bigoplus_{\sigma^{\Cnorm}}
 m_{\mathrm{disc}}(\sigma^{\Cnorm})\otimes(\sigma_f^{\Cnorm})^K\otimes
 H^q_{\mathrm{coh}}(\sigma_\infty^{\Cnorm},\kappa)
\]
and denote its cuspidal summand by $\mathcal D^q_{\mathrm{cusp}}(K,\kappa)$.
The twist serves only to define the multiplicities and the $L^2$ condition.

\begin{proposition}[Interior cohomology and the discrete spectrum]\label{prop:central-coherent-reduction}
For every neat compact open $K\subset G(\A_{F,f})$,
$\kappa\in X^*(T^c)^{M,+}$ and $q\ge0$, there is a canonical inclusion
\begin{equation}
 \mathcal D^q_{\mathrm{cusp}}(K,\kappa)
 \lhook\joinrel\longrightarrow H^q(K,\kappa).
\label{eq:interior-automorphic}
\end{equation}
Every interior class has a harmonic automorphic representative
square-integrable modulo the center after the above twist. In canonical
cohomology one has
\begin{equation}
 H^q(K,\kappa)\subset
 \operatorname{im}\!\left(\mathcal D^q(K,\kappa)\longrightarrow
 H^q(\operatorname{Sh}^{\mathrm{tor}}_{K,\Sigma},\mathcal V_\kappa)\right).
\label{eq:interior-discrete-source}
\end{equation}
\end{proposition}
\begin{proof}
\emph{Passage to the covers.}
Equip the bundle over $\mathscr D$ with a Hermitian metric invariant
under the derived real group. For $\gamma\in\Gamma_a$, the scalar
part of $\gamma$ multiplies squared norms by
\[
 \prod_y\simil(\gamma_y)^b
 =\Nm_{F/\Q}(\simil(\gamma))^b=1.
\]
Here $\simil(\gamma)$ is a totally positive unit. Thus the metric
descends to $X_a$, and the deck transformations on $Y_a$ are isometries.
Pullback and deck averaging preserve harmonicity and square-integrability.
They preserve cuspidality as well, since the two groups have the same
rational unipotent radicals and passage to a finite cover changes the
lattices of integration by at most finite index.

Apply \cite[Thm.~2.7(a),(b)]{Har90} to $(G^*,X^*)$
by Lemma~\ref{lem:central-descent-Gstar}(ii).
Harris works in the direct limit over levels. Taking $K^*$-invariants
recovers level $K^*$ by finite descent, as in part~(iii) of the lemma.
For a $K^*$-invariant class, choose an open normal subgroup
$K_1^*\subset K^*$ fixing a representative and average it over $K^*/K_1^*$. Extend classes or forms on $Y_a$ by zero on the
other components and restrict the resulting comparisons back to $Y_a$.

Cuspidal harmonic forms thus inject into interior cohomology on $Y_a$,
and every interior class has a square-integrable automorphic harmonic
representative in canonical cohomology. The class maps commute with
deck transformations by their description on differential forms
\cite[\S\S2.4--2.6]{Har90}, \cite[Cor.~(3.4)]{HarJDG}.
The resolution of the canonical and subcanonical extensions by these forms
in several variables is treated in \cite[Cor.~2.2.5, Prop.~2.6.3]{HZ01}.
For the canonical extension see also \cite[Rems.~2.3 and~3.7]{Su24}.
For an interior class pulled back from $X_a$, average its representative
over $\Delta_a$. It descends to a representative of the given class by
Lemma~\ref{lem:central-descent-Gstar}(iii). The cuspidal injection
descends by the same lemma.

\smallskip\noindent\emph{Return to $G$.}
Lift the forms on $\bigsqcup_a X_a$
to $G(F)\backslash G(\A_F)/K$ as in \cite[(2.4.2)]{Har90}.
Their archimedean central character is inverse to that of the coefficient.
The possible global central characters differ by characters of the
finite group
\[
 F^\times\backslash\A_F^\times/
 \bigl(F_\infty^\times(K\cap Z(G)(\A_{F,f}))\bigr).
\]
After twisting by $|\simil|^{b/2}$ the central action is unitary.
Square-integrability modulo the center follows from that on the finitely
many components.

By the definition in \cite[\S\S1.5, 2.6]{Har90}, the representatives
on the covering varieties are finite under the center of the enveloping
algebra. In particular they are finite under
$Z(U(\mathfrak g_\infty^{\mathrm{der}}))$. This property passes to
restrictions and deck averages since the derived Lie algebras agree and
deck transformations act through inner automorphisms on the complexified
derived algebra. The remaining Lie algebra directions are central and
act by the prescribed character. Thus the lifted forms are
$\widetilde K_\infty$-finite and $Z(U(\mathfrak g_\infty))$-finite,
with the same growth conditions on the common symmetric domains.
Consequently they belong to the discrete spectrum after the twist.
Since the central characters cancel in the relative complexes,
the harmonic calculation reduces to the derived group, where the twist
is trivial. The decomposition into irreducibles and the identification
of harmonic cochains with relative cohomology
\cite[(3.0.1)--(3.0.2), Prop.~3.2.2]{Har90}
give \eqref{eq:interior-automorphic} and \eqref{eq:interior-discrete-source}.
\end{proof}

Write $R_x$ for right translation by $x$ on automorphic forms.

\begin{lemma}[Hecke action]\label{lem:coherent-hecke-action}
The maps in \eqref{eq:interior-automorphic} and
\eqref{eq:interior-discrete-source} are Hecke-equivariant, with
\[
 [KgK]f=\sum_{x\in KgK/K}R_x f.
\]
At $K=K_\ell^{\mathrm{BP}}K^\ell$ a $\xi$-refined eigenvector
has eigencharacter $\xi\delta_B^{-1/2}$ on $T_\ell^+$.
\end{lemma}
\begin{proof}
Put $K'\coloneqq K\cap gKg^{-1}$.
On the open Shimura varieties the projections from level $K'$
are $p_1[x,a]=[x,a]$ and $p_2[x,a]=[x,ag]$.
In the complex description of the bundle
\cite[Rem.~4.1.3]{BoxerPilloni}, $g$ acts on the finite adelic
coordinate alone. Thus the identification
$p_2^*\mathcal V_\kappa\simeq p_1^*\mathcal V_\kappa$ introduces
no weight factor. Pullback along $p_2$ corresponds to $R_g$.

By neatness the stabilizers on the domain are rational scalars.
Every such scalar in $K$ lies in $K'$ since $g$ commutes with it.
Thus the fiber of $p_1$ is indexed by $K/K'$, and the trace after
pullback gives $\sum_{k\in K/K'}R_{kg}$, as claimed.

In the Dolbeault complexes with growth conditions
\cite[Thm.~2.4.1, Lemma~2.4.3]{Har90}, translations preserve the
growth conditions, as is seen on the component covers. The trace
extends the finite \'etale trace. On the canonical and subcanonical
sheaves it therefore agrees by torsion-freeness with the toroidal
trace of \cite[Thm.~4.1.8, \S4.2.1]{BoxerPilloni}.
Now apply \eqref{eq:raw-refinement} at each $v\mid\ell$.
\end{proof}

For algebraic comparison choose a finite extension of the reflex field
over which the group splits and the homogeneous bundle is defined
\cite[\S1.1]{Har90}, \cite[\S4.1.1]{BoxerPilloni}.
GAGA and flat base change via $\iota$ identify the complex interior
cohomology Hecke-equivariantly with the $\lql$-valued
interior cohomology of \cite{BoxerPilloni}.

In particular, every simultaneous eigensystem for the spherical algebra
away from $S$ and the positive operators at $\ell$ on
$H^q(K,\kappa)$ occurs in a summand of $\mathcal D^q(K,\kappa)$.
Indeed, localization at its kernel is exact, so
\eqref{eq:interior-discrete-source} gives a nonzero localization of
some summand. In that finite-dimensional summand the generalized
eigenspace contains a common eigenvector. Conversely, for a cuspidal
summand the injection \eqref{eq:interior-automorphic} realizes every
such eigenvector in interior cohomology.

\smallskip\noindent\emph{The coherent degree.}
For a cohomological $\sigma^{\Cnorm}$, write
$\nu_{\mathrm{alg}}(\sigma^{\Cnorm})+\rho$ for the dominant representative
of its infinitesimal character. Twisting to $\sigma$ changes
only the central coordinate. For the input $\pi^{\Cnorm}$ of
Theorem~\ref{thm:QS-automorphic}, take an irreducible algebraic
coefficient $\Xi$ and $m$ such that
\[
 H^m(\mathfrak g_\infty,\widetilde K_\infty;
       \pi_\infty^{\Cnorm}\otimes\Xi)\ne0.
\]
In \eqref{eq:weight-shift} use $\nu_{\mathrm{alg}}=
\nu_{\mathrm{alg}}(\pi^{\Cnorm})$.

\begin{lemma}[The coherent degree]\label{lem:coherent-degree}
For some $w\in{}^{M}W$, one has
$\kappa_w\in X^*(T^c)^{M,+}$ and
$H^q_{\mathrm{coh}}(\pi_\infty^{\Cnorm},\kappa_w)\ne0$ with
\begin{equation}
                 q=m-d+\len(w).
\label{eq:coherent-degree}
\end{equation}
\end{lemma}
\begin{proof}
By Wigner's lemma the highest weight of $\Xi$ is
$\lambda_\Xi=-w_0\nu_{\mathrm{alg}}$. Its scalar weights are parallel by \S\ref{ss:normalization}.
Hence every $\kappa_w$ descends to $T^c$
by Lemma~\ref{lem:weyl-kappa}(ii).

Harris's relative BGG spectral sequence \cite[Prop.~4.4.12]{Har90}, which is purely algebraic and does not need his hypothesis on the center, is
\[
 E_1^{p,q}=
 \bigoplus_{\substack{v\in{}^{M}W\\\len(v)=p}}
 H^q_{\mathrm{coh}}\bigl(\pi_\infty^{\Cnorm},v(\lambda_\Xi+\rho)-\rho\bigr)
 \ \Longrightarrow\
 H^{p+q}(\mathfrak g_\infty,\widetilde K_\infty;
              \pi_\infty^{\Cnorm}\otimes\Xi).
\]
Some summand with $p+q=m$ is nonzero, by convergence alone.
Writing $v=c(w)$ identifies its weight with $\kappa_w$ and
$p$ with $d-\len(w)$ by Lemma~\ref{lem:weyl-kappa}.
\end{proof}

\smallskip\noindent\emph{Spherical Hecke operators.}
Let $\mathcal H^S$ denote the spherical Hecke algebra away from
$S$ over $L$, and $\mathcal H^S_{\mathcal O}$ its
$\mathcal O_L$-subalgebra generated by the characteristic functions
of hyperspecial double cosets, with each hyperspecial subgroup of
volume $1$. For $\sigma^{\Cnorm}$ unramified outside $S$, write
$\psi_{\sigma^{\Cnorm}}\colon\mathcal H^S\to\lql$
for its eigensystem.

For $v\notin S$, identify the hyperspecial level with $K_v=G(\mathcal O_{F_v})$ by conjugation.
Let $\Sat_v$ be the $\delta_{B_v}^{1/2}$-normalized Satake isomorphism. For
$(r,b_r)\in\{(\std,0),(\spin,1),(\cN,2)\}$
and $j\ge1$, put
\begin{equation}\label{eq:L-hecke-functions}
 h_{C,v}^{r,j}\coloneqq\Sat_v^{-1}
       \bigl(s\mapsto\Tr r(s^j)\bigr),
 \qquad
 h_{L,v}^{r,j}\coloneqq\iota(q_v^{-b_r a_G j})h_{C,v}^{r,j}.
\end{equation}
Here $b_r$ is the exponent of the scalar action. Thus
\eqref{eq:normalization} gives
\[
 \psi_{\sigma^{\Cnorm}}(h_{L,v}^{r,j})
 =\iota\bigl(\Tr r(c_v(\sigma)^j)\bigr).
\]
We extend scalars to $L'\coloneqq L(\iota(q_v^{1/2}):v\notin S)$
where necessary. This is a finite extension since
$\mathbb Z_\ell^\times/(\mathbb Z_\ell^\times)^2$ is finite.
The Adams character $s\mapsto\Tr r(s^j)$ is an integral
linear combination of irreducible characters. Gross's integral Satake
isomorphism \cite[Prop.~3.6, (3.12)]{GrossSatake} and $q_v\in\mathbb Z_\ell^\times$
therefore put both operators in
$\mathcal H^S_{\mathcal O}\otimes_{\mathcal O_L}\mathcal O_{L'}$.

The cocharacter $x\mapsto\diag(xI_n,I_n)$ is minuscule and pairs
with $\rho$ to give $a_G$. By \cite[(3.13), (3.15)]{GrossSatake},
\[
 h_{L,v}^{\spin,1}=q_v^{-2a_G}\mathbf 1_{K_v\diag(\varpi_v I_n,I_n)K_v},
 \qquad
 h_{L,v}^{\cN,1}=q_v^{-2a_G}\mathbf 1_{K_v(\varpi_v I_{2n})K_v}.
\]
Both already lie in $\mathcal H^S_{\mathcal O}$ since $2a_G\in\mathbb Z$.

\subsection{The Bruhat filtration and specialization}\label{subsec:bruhat}

Put $K\coloneqq K_\ell^{\mathrm{BP}}K^\ell$.
Write $Z_r^\pm$ for the closed subsets of
$\operatorname{Sh}^{\mathrm{tor}}_{K,\Sigma}$ obtained by pulling back
the Bruhat filtrations along the truncated Hodge--Tate map
$\pi^{\mathrm{tor}}_{\mathrm{HT},K_\ell}$
\cite[\S5.5.2]{BoxerPilloni}. Put
$\mathscr C\coloneqq L[T_\ell^+/T_\ell^0]\otimes_L\mathcal H^S$,
where $t$ acts by the unnormalized double coset at $\ell$
\cite[Lemma~3.5.8]{BoxerPilloni}.

\begin{lemma}[Tame Hecke equivariance]\label{lem:tame-hecke-bruhat}\leavevmode\par\nobreak
\QSPart{i} For $g\in G(\A_{F,f}^{\ell})$, the operators $[KgK]$
act compatibly on
\[
 R\Gamma_{Z_r^\pm/Z_s^\pm}
   (\operatorname{Sh}^{\mathrm{tor}}_{K,\Sigma},\mathcal V_\kappa)
 \quad(0\le r\le s\le d+1)
\]
and on the analogous complexes for $\mathcal V_\kappa(-D)$.
They commute with the operators for $t\in T_\ell^\pm$ and give the
usual Hecke action for $(r,s)=(0,d+1)$.

\QSPart{ii} The plus spectral sequences of \cite[Thm.~5.5.1]{BoxerPilloni},
the interior Cousin complex, and the maps and stratum decompositions
in \cite[Cor.~5.8.1]{BoxerPilloni} are $\mathscr C$-equivariant.

\QSPart{iii} The tame operators act in the same way on the locally analytic cohomology with supports of \cite[\S6.4]{BoxerPilloni}, for a fixed weight and in families.
They commute there with $T_\ell^+$, with specialization of the weight, with the maps from algebraic coefficients, and with the map from the subcanonical to the canonical extension.
\end{lemma}
\begin{proof}
The Hodge--Tate map is equivariant for $G(\A_{F,f})$ acting
through its $\ell$-component \cite[Thm.~4.4.45, Prop.~4.4.53(2),
Thm.~4.5.2]{BoxerPilloni}. Thus on a common toroidal refinement the
projections for $g$ satisfy
\[
 \pi^{\mathrm{tor}}_{\mathrm{HT},K_\ell}\circ p_1
 =\pi^{\mathrm{tor}}_{\mathrm{HT},K_\ell}\circ p_2.
\]
The two inverse images agree for each $Z_r^\pm$ and for each stratum.
The construction of \cite[\S\S5.2.1, 5.2.3, 5.3.1]{BoxerPilloni}
therefore gives the operators on cohomology with supports, recovering
\cite[\S4.2.1]{BoxerPilloni} for full support.

Since $g$ and $t$ have disjoint supports, both orders of composition give the same correspondence for $KgtK=KtgK$.
Indeed the intermediate level for the composite is
$K\cap gKg^{-1}\cap tKt^{-1}=K\cap gtK(gt)^{-1}$.
The pullback and trace calculation of \cite[\S4.2.2]{BoxerPilloni} applies with supports, since the tame projections have identical inverse images of the filtration.
See also \cite[Lemma~5.5.4]{BoxerPilloni}.
Thus the tame operators also commute with the finite-slope projector.
Passing to the spectral sequences and then to the image of the map
from subcanonical to canonical Cousin complexes proves (ii)
\cite[\S\S5.5.5--5.5.6, 5.8]{BoxerPilloni}.

The supports in \cite[\S6.4]{BoxerPilloni} are again inverse images under the Hodge--Tate map.
The locally analytic sheaves are constructed from a reduction of the de Rham torsor which depends only on this map and on the level at $\ell$ \cite[\S\S4.6.8, 6.3.1]{BoxerPilloni}.
Hence $p_1$ and $p_2$ pull them back to the same sheaf at level $K\cap gKg^{-1}$, compatibly with the maps from algebraic coefficients \cite[Prop.~6.3.6]{BoxerPilloni}.
The argument for (i) now gives (iii).
\end{proof}

\smallskip\noindent\emph{Specialization at a weight.}
Fix $w\in{}^{M}W$ and put $q\coloneqq\len(w)$.
For $\eta\in\mathcal W$, write $H^q_{w,\mathrm{an}}(K^\ell,\eta)$
for the locally analytic overconvergent cohomology of weight $\eta$
with supports at the stratum $w$ as in
\cite[\S6.4.1, Thms.~6.4.5 and~6.4.10]{BoxerPilloni}.
The argument $\mathrm{cusp}$ denotes the subcanonical extension.
On the plus finite-slope parts, the map from the subcanonical to the
canonical extension gives the interior group
\begin{equation}
\begin{aligned}
 &\overline H^q_{w,\mathrm{an}}(K^\ell,\eta)^{+,\mathrm{fs}}\\
 &\quad\coloneqq\operatorname{im}\Bigl(
   H^q_{w,\mathrm{an}}(K^\ell,\eta,\mathrm{cusp})^{+,\mathrm{fs}}
   \longrightarrow
   H^q_{w,\mathrm{an}}(K^\ell,\eta)^{+,\mathrm{fs}}\Bigr).
\end{aligned}
\label{eq:specialized-analytic-interior}
\end{equation}
A locally algebraic eigensystem of weight $\eta$ \emph{occurs on $w$} if it occurs in this group.

\smallskip\noindent\emph{Interior cohomology in families.}
Let $T^d$ be the maximal $\Q_\ell$-split subtorus of
$(T_{\Q})_{\Q_\ell}$. Order $X^*(T^d)_{\R}$ by
the cone generated by the simple relative roots. Let
$\operatorname{val}:T_\ell\to X_*(T^d)_{\Q}$ be the valuation
map of \cite[\S5.9]{BoxerPilloni}. For a continuous character $\lambda$
of $T_\ell$ the slope is determined by
\[
 \langle\operatorname{slope}(\lambda),\operatorname{val}(t)\rangle
       =v_\ell(\lambda(t)).
\]
In comparisons with slopes we restrict algebraic weights to $T^d$.
For an $M$-dominant weight $\kappa$, put
\[
 C(\kappa)^+\coloneqq\{u\in{}^{M}W:
      -u^{-1}w_{0,M}(\kappa+\rho)\in X^*(T^c)^+_{\R}\}.
\]
For a locally algebraic point $z$ and $w\in{}^{M}W$, write
\[
 \kappa_{z,w}\coloneqq-w_{0,M}w(\nu_{z,\mathrm{alg}}+\rho)-\rho,
 \qquad \lambda_z\coloneqq\operatorname{slope}(\lambda_{\mathrm{BP},z}^{\mathrm{sm}}).
\]

We use the following facts from \cite{BoxerPilloni} at the neat level
$K_\ell^{\mathrm{BP}}K^\ell$, with tame equivariance as in Lemma~\ref{lem:tame-hecke-bruhat}.
On a slope-adapted chart we use the same cutoff for an analytic family and its fibers.

\QSPart{BP1} \emph{Interior Cousin complex.}
For $\kappa\in X^*(T^c)^{M,+}$, write $\mathbf 1$ for the trivial
character at $\ell$. As above, a bar denotes the image from the
subcanonical to the canonical extension. In the notation of
\cite[Cor.~4.2.16(1), Thm.~5.4.14 and \S5.8]{BoxerPilloni},
\[
 \overline H^q(K^\ell,\kappa,\mathbf 1)^{+,\mathrm{fs}}
 =H^q(K,\kappa)^{+,\mathrm{fs}},
\]
and $\overline H^q_w(K^\ell,\kappa,\mathbf 1)^{+,\mathrm{fs}}$ is the
corresponding overconvergent interior group on $w$ with algebraic
coefficients. By \cite[Cor.~5.8.1]{BoxerPilloni} the classical group
is a $\mathscr C$-equivariant subquotient of the degree-$q$ term of
the interior Cousin complex
\[
 \bigoplus_{\len(w)=q}\overline H^q_w(K^\ell,\kappa,\mathbf 1)^{+,\mathrm{fs}}.
\]

\QSPart{BP2} \emph{Interior cohomology in families}
\cite[Prop.~6.9.4(1)--(3)]{BoxerPilloni}.
On a slope-adapted chart over $W_0\coloneqq\operatorname{Spa}(R_0,R_0^+)$
with analytic slope bound $h_{\mathrm{an}}$, the locally analytic interior module
$\mathscr M_w$ in degree $\len(w)$ is finite and torsion free over $R_0$.
At $\eta\in W_0$ there is a Hecke-equivariant surjection
\[
 \mathscr M_w\otimes_{R_0} k(\eta)\twoheadrightarrow
 \overline H^{\len(w)}_{w,\mathrm{an}}(K^\ell,\eta)^{+,\le h_{\mathrm{an}}}.
\]
For $\nu\coloneqq-w^{-1}w_{0,M}(\kappa+\rho)-\rho$, the comparison
\[
 \overline H^{\len(w)}_w(K^\ell,\kappa,\mathbf 1)^{+,\mathrm{fs}}
 \hookrightarrow
 \overline H^{\len(w)}_{w,\mathrm{an}}(K^\ell,\nu)^{+,\mathrm{fs}}
\]
preserves tame eigenvalues and sends an unnormalized $T_\ell^+$-character
$\lambda$ to $\nu\lambda$
\cite[\S6.5.4, Lemma~6.3.11]{BoxerPilloni}.
Thus for a controlling $t_0\in T_\ell^+$ a classical cutoff $h$ corresponds to the analytic cutoff $h+\val(\nu(t_0))$.

\QSPart{BP3} \emph{Support} \cite[Thms.~6.9.3 and~6.9.6]{BoxerPilloni}.
The support $E^!_w$ of the interior sheaf on $w$ is locally finite
over $\mathcal W$ and, if nonempty, equidimensional of dimension
$n[F:\Q]+1$. Varying the slope bound in \textup{(BP2)} shows that it contains every eigensystem
occurring in the specialized analytic interior group.

\QSPart{BP4} \emph{Classicality} \cite[Cor.~6.8.4 and Thm.~5.12.3]{BoxerPilloni}.
Suppose $z$ has algebraic weight, $\nu_{z,\mathrm{alg}}$
is regular dominant, and the smooth slope $\lambda_z$ satisfies
\eqref{eq:QS-sufficient-sss} for $w$ (see \S\ref{subsec:classicality} for the two Weyl actions).
Then the analytic interior eigenspace on $w$ identifies with the
corresponding eigenspace in
$\overline H^{\len(w)}(K^\ell,\kappa_{z,w},\mathbf 1)^{+,\mathrm{fs}}$
with torus character $\lambda_{\mathrm{BP},z}^{\mathrm{sm}}$.
Indeed, $\kappa_{z,w}+\rho$ is regular and $C(\kappa_{z,w})^+=\{w\}$.
The comparisons for the subcanonical and canonical extensions
respect the map between them, so they identify its images after the twist in \textup{(BP2)}.

\QSPart{BP5} \emph{Interior slope bound} \cite[Thm.~6.10.1(1)]{BoxerPilloni}.
If $\nu_{\mathrm{BP}}$ occurs on
$\overline H^{\len(w)}_{w,\mathrm{an}}(K^\ell,\eta)^{+,\mathrm{fs}}$
at any locally algebraic weight $\eta$, then
$\val(\nu_{\mathrm{BP}}(t))\ge0$ for every $t\in T_\ell^+$.
This bound concerns the full character.
Its proof uses \cite[Cor.~5.10.12]{BoxerPilloni} and hence the degeneration of the dual BGG spectral sequence.
For $(G_{\Q},X)$ this holds by \cite[Thm.~5.13.1]{BoxerPilloni}, \cite[Thm.~6.1.10]{LanLiuZhu}.

\smallskip\noindent\emph{The Hecke algebra and the support.}
In the construction of \cite[\S6.9]{BoxerPilloni} we work over $L$,
retain the weight $\omega_{\mathrm{BP}}$ as in \S\ref{subsec:weights},
and use precisely the tame algebra $\mathcal H^S$. Thus on a finite-slope
chart we take the image of the algebra generated over the weight ring by
$T_\ell^+$ and $\mathcal H^S$ on $\bigoplus_w \mathscr M_w$.
The actions commute by Lemma~\ref{lem:tame-hecke-bruhat} and are compatible
with restriction and slope decomposition. This construction permits us to
choose $S$ place by place, even above a single rational prime.
Write $E^!\coloneqq\bigcup_w E^!_w$ for the resulting support,
$\psi$ for the spherical eigensystem and $\nu_{\mathrm{BP}}$
for the character extending the $T_\ell^+$-eigenvalues. We take
\[
 E\coloneqq(E^!)_{\mathrm{red}},\qquad E_w\coloneqq(E_w^!)_{\mathrm{red}}.
\]

\smallskip\noindent\emph{From a classical class to the eigenvariety.}
Fix a cuspidal cohomological $\sigma^{\Cnorm}$ with
$(\sigma_f^{\Cnorm,\ell})^{K^\ell}\ne0$.
Choose accessible refinements $\xi\coloneqq(\xi_v)_{v\mid\ell}$ of
$\sigma_\ell^{\Cnorm}$ and a pair $(\kappa,q)$ with
$\kappa\in X^*(T^c)^{M,+}$ and
$H^q_{\mathrm{coh}}(\sigma_\infty^{\Cnorm},\kappa)\ne0$.
For $u\in{}^{M}W$ put
\[
 \nu(u)\coloneqq-u^{-1}w_{0,M}(\kappa+\rho)-\rho.
\]
This lies in $X^*(T^c)$ since $\rho+v\rho$ belongs to the root
lattice for every $v\in W$ and $\kappa$ is trivial on $Z_s$.

\begin{lemma}[The specialized interior class]\label{lem:base-point-specialized}
There exists $w'\in{}^{M}W$
of length $q$ with the following properties.

\QSPart{a} The eigensystem
$\bigl(\nu(w')\xi\delta_B^{-1/2},\psi_{\sigma^{\Cnorm}}\bigr)$
occurs on $w'$ at weight $\nu(w')$.

\QSPart{b} The corresponding point belongs to $E_{w'}(\lql)$.
\end{lemma}
\begin{proof}
\emph{The classical class.}
Let $\theta$ be the character of $\mathscr C$ given by
$\xi\delta_B^{-1/2}$ and $\psi_{\sigma^{\Cnorm}}$.
By Lemma~\ref{lem:native-Jacquet} there are simultaneous eigenvectors
at the chosen level for each $\xi_v$. Tensor them with a nonzero tame
invariant and a nonzero coherent class at infinity.
Proposition~\ref{prop:central-coherent-reduction} and Lemma~\ref{lem:coherent-hecke-action} give a nonzero
$\theta$-eigenvector in $H^q(K,\kappa)$. Since this space is
finite-dimensional over $L$ before scalar extension, the image
algebra is finite-dimensional, so we may enlarge $L$ to contain
the values of $\theta$. All positive torus eigenvalues are nonzero.
Thus $\theta$ occurs in $H^q(K,\kappa)^{+,\mathrm{fs}}$.

\smallskip\noindent\emph{Passage to a stratum.}
Apply \textup{(BP1)} to this group.
Choose $t_0\in T_\ell^+$ strictly
contracting all positive root subgroups and set
$h\coloneqq v_\ell(\theta(t_0))$. Taking slopes $\le h$ for $t_0$
and localizing at $\ker\theta$ are exact
\cite[\S5.1.1, Lemma~5.1.2]{BoxerPilloni}. The result is nonzero on
the subquotient, hence on some summand indexed by $w'$.
Its finite-dimensional slope space therefore contains a nonzero
$\theta$-eigenvector.

\smallskip\noindent\emph{Passage to analytic cohomology.}
Write $\nu\coloneqq\nu(w')$. By \textup{(BP2)} our eigenvector maps injectively into the specialized analytic interior group on $w'$ at $\nu$, with torus character $\nu\xi\delta_B^{-1/2}$.
This proves (a), and \textup{(BP3)} gives (b).
\end{proof}

This argument imposes no small-slope, regularity or temperedness hypothesis.
In particular, for the coefficient $\kappa_w$ of
Lemma~\ref{lem:coherent-degree}, the stratum $w'$ found here can differ
from $w$ \cite[Prop.~6.9.7, Ex.~6.9.8, Rem.~6.9.9]{BoxerPilloni}.
The weight $\nu(w')$ need not be dominant. The first deformation
will move it into the regular dominant chamber.

\section{The interior eigenvariety and uniform Hecke congruences}
\label{sec:eigenvariety-package}

We first find a range of weights in which classicality holds on all Bruhat strata.
We then prove that the resulting regular cuspidal points are dense on every
branch through a classical point. Finally, we use overconvergent Betti
cohomology to control all tame spherical operators on a single neighborhood.

\subsection{Classicality on all strata}\label{subsec:classicality}

We use the root order, the smooth slope $\lambda_z$ and the weight $\kappa_{z,w}$ introduced in \S\ref{subsec:bruhat}.
For $\kappa=\kappa_{z,w}$, the strongly small slope condition
$+,\mathrm{sss}_w(\nu_{z,\mathrm{alg}})$ of
\cite[Def.~5.11.14]{BoxerPilloni} follows from
\begin{equation}\label{eq:QS-sufficient-sss}
\begin{aligned}
 \lambda_z&\not\ge u^{-1}w_{0,M}\kappa
     &&(u\in{}^{M}W\setminus C(\kappa)^+),\\
 \lambda_z&\not\ge w^{-1}w_{0,M}u\kappa
     &&(1\ne u\in W_{M}).
\end{aligned}
\end{equation}
These are the first alternatives in the two families of disjunctions there.

\smallskip\noindent\emph{Remark on the Weyl action.}
The second family in \cite[Def.~5.11.14]{BoxerPilloni} uses $u\kappa$, whereas the BGG comparison in \cite[Thms.~6.5.5 and~6.8.3, Cor.~6.8.4]{BoxerPilloni} involves
$u\cdot\kappa\coloneqq u(\kappa+\rho)-\rho$.
With the shifted action the disjunction reads
\[
 \lambda_z\not\ge b_u\quad\text{or}\quad
 \lambda_z\not\ge b_u+w^{-1}(2\rho_{\mathrm{nc}}),
 \qquad b_u\coloneqq w^{-1}w_{0,M}(u\cdot\kappa).
\]
The second line of \eqref{eq:QS-sufficient-sss} implies the first of these
alternatives since
\[
 w^{-1}w_{0,M}(u\cdot\kappa-u\kappa)
   =w^{-1}w_{0,M}(u\rho-\rho)\in\mathbb Z_{\ge0}\Phi^+.
\]
Indeed, $\rho-u\rho$ is a sum of positive Levi roots,
$w_{0,M}\Phi_M^+=-\Phi_M^+$, and $w^{-1}\Phi_M^+\subset\Phi^+$.
Thus \eqref{eq:QS-sufficient-sss} suffices for both formulations.
\smallskip

Write $\Delta$ for the simple roots in one factor of type $C_n$
and $s_\alpha$ for the reflection in $\alpha\in\Delta$.
Fix a derived weight $\lambda$ with
$\langle\lambda,\alpha^\vee\rangle>R\ge0$ for all $\alpha\in\Delta$.

\begin{lemma}[Support of a Weyl displacement]\label{lem:root-support}
For every Weyl element $g$, the simple-root coefficients of
$\lambda-g\lambda$ are nonnegative. If $g\ne1$, some coefficient
exceeds $R$. For any $\alpha\in\Delta$ with $g\notin\{1,s_\alpha\}$,
one such coefficient occurs outside $\alpha$.
\end{lemma}
\begin{proof}
A reduced expression $g=s_{\gamma_1}\cdots s_{\gamma_t}$ gives
\begin{equation}
 \lambda-g\lambda
    =\sum_{k=1}^t
       \langle\lambda,\gamma_k^\vee\rangle\,s_{\gamma_1}\cdots s_{\gamma_{k-1}}\gamma_k.
 \label{eq:root-displacement-expansion}
\end{equation}
All roots on the right are positive, and for $g\ne1$ the first term
contributes more than $R$ at $\gamma_1$. If $g\notin\{1,s_\alpha\}$,
take the first $\gamma_k=\beta\ne\alpha$. The corresponding root is
$\beta$ or $s_\alpha\beta$, each with $\beta$-coefficient $1$.
\end{proof}

Recall the projection $P$ and slopes $\varsigma$ of \S\ref{subsec:weights}.
The projected smooth slope is $\varsigma-P(\nu_{\mathrm{alg}})$.
Both sides of the root comparisons are scaled by $1/e_v$ at $v$, which preserves the positive-root cone.

\begin{lemma}[A common cone of classical weights]\label{lem:common-deep-cone}
For $\varsigma$ in a fixed bounded set, there is a rational $R\ge0$
such that every allowed algebraic weight $\nu_{\mathrm{alg}}$ with
\begin{equation}
 \bigl\langle\nu_{\mathrm{alg},y}+\rho,
                  \alpha_b^\vee\bigr\rangle>R
 \qquad\text{for all embeddings $y$ and simple roots $\alpha_b$}
 \label{eq:common-cone-gaps}
\end{equation}
satisfies \eqref{eq:QS-sufficient-sss} for every $w\in{}^{M}W$.
In particular, the smooth slope satisfies the strongly small slope
condition for all $w$.
\end{lemma}
\begin{proof}
It suffices to show that each projected difference lies outside the positive-root cone.
Write $\nu^+\coloneqq\nu_{\mathrm{alg}}+\rho$ and
$\kappa_w\coloneqq-w_{0,M}w\nu^+-\rho$, integral and $M$-dominant
by Lemma~\ref{lem:weyl-kappa}(ii). Since $\nu^+$ is regular dominant,
$u^{-1}w\nu^+$ is dominant exactly when $u=w$, so $C(\kappa_w)^+=\{w\}$.

In the first comparison, $u\ne w$ and
\begin{equation}
\begin{split}
 &\varsigma-P(\nu_{\mathrm{alg}})-P(u^{-1}w_{0,M}\kappa_w)\\
 &\qquad=\varsigma+P(\rho+u^{-1}w_{0,M}\rho)-P(\nu^+-u^{-1}w\nu^+).
\end{split}
 \label{eq:common-cone-first}
\end{equation}
In the second, $g\coloneqq w^{-1}w_{0,M}uw_{0,M}w\ne1$ and
\begin{equation}
\begin{split}
 &\varsigma-P(\nu_{\mathrm{alg}})-P(w^{-1}w_{0,M}u\kappa_w)\\
 &\qquad=\varsigma+P(\rho+w^{-1}w_{0,M}u\rho)-P(\nu^+-g\nu^+).
\end{split}
 \label{eq:common-cone-second}
\end{equation}
Thus both differences have the form $b-P(\nu^+-g\nu^+)$ for
$g\ne1$, with the simple-root coefficients of $b$ uniformly bounded
in absolute value by some $C_0$. Choose a rational $R\ge\max_{v\mid\ell}e_v C_0$.
At an embedding $y$ above $v$ with $g_y\ne1$,
Lemma~\ref{lem:root-support} gives a coefficient exceeding $R$ in
$\nu^+_y-g_y\nu^+_y$. All other embeddings contribute
nonnegatively, so the corresponding coefficient of the difference at $v$
is $<C_0-R/e_v\le0$.
\end{proof}

A \emph{deep open cone} is a nonempty open rational polyhedron whose
recession cone has nonempty interior in the space of allowed algebraic
weights. Fix an algebraic weight $\nu_0\in\mathcal W$ and a finite-index
lattice $\Lambda\subset X^*(T^c)$ of allowed increments trivial on the
torsion of $T_{\mathrm{BP}}^0$. This incorporates the parity conditions
on weights. Let $\mathscr C_0\subset\nu_0+\Lambda\otimes_{\mathbb Z}\R$
be a deep open cone. We identify each hyperplane in the derived
weight space with its inverse image in the full weight space.

\begin{lemma}[Weight cones and hyperplane avoidance]\label{lem:weight-cones}\leavevmode\par\nobreak
\QSPart{i} For every $r\ge0$, the weights in
$\mathscr C_0\cap(\nu_0+\ell^r\Lambda)$ are Zariski dense in every
sufficiently small polydisc about $\nu_0$ and accumulate at $\nu_0$.

\QSPart{ii} Given finitely many proper affine hyperplanes in the derived weight
space, $\mathscr C_0$ contains a deep open subcone avoiding them all.
If $\mathscr C_0$ lies in the regular dominant chamber, the subcone may
also satisfy any prescribed lower bounds on the simple-coroot gaps.
\end{lemma}
\begin{proof}
\textup{(i)} We spell out the argument of \cite[Prop.~2.1.3]{TaibiEigenvarieties}.
Since $L$ splits $T^c$, the differentials of a basis of $\Lambda$
form an $L$-basis of the tangent space of $\mathcal W$.
In logarithmic coordinates centered at $\nu_0$, a linear change of
variables therefore identifies $\nu_0+\ell^r\Lambda$ with
$\ell^r\mathbb Z^{n[F:\Q]+1}$ for sufficiently large $r$.
We may increase $r$ to stay within the given polydisc.

Choose $\lambda_0\in\Lambda$ in the interior of the recession cone.
For every $x\in\nu_0+\ell^r\Lambda$ and $s\ge r$ one has
$x+q\ell^s\lambda_0\in\mathscr C_0$ for all sufficiently large positive
integers $q$. Hence the constrained weights are dense in
$\nu_0+\ell^r(\Lambda\otimes\mathbb Z_\ell)$ for the $\ell$-adic
topology. By continuity an analytic function vanishing on these weights vanishes on this entire product of $\mathbb Z_\ell$-lattices.
The one-variable identity theorem in each coordinate gives Zariski density. Increasing $r$ gives accumulation.

\QSPart{ii} Choose a rational interior direction $v$ of the
recession cone outside the kernels of the linear parts of the given
hyperplanes. On a narrow full-dimensional open rational polyhedral cone
$K'$ around $v$ inside the recession cone, each linear part has constant
strict sign. For a rational $x_0\in\mathscr C_0$ and sufficiently large
rational $t$, the translate $x_0+tv+K'$ then avoids all the hyperplanes
and lies in $\mathscr C_0$. If $\mathscr C_0$ is regular dominant, so is
$v$, and increasing $t$ imposes the desired lower bounds.
\end{proof}

\subsection{The interior eigenvariety}

Take $(\sigma^{\Cnorm},\xi,\kappa,q)$ as in
Lemma~\ref{lem:base-point-specialized}. For each $w'$ satisfying its
conclusion, write $\nu\coloneqq\nu(w')$.
The resulting point $x\coloneqq x_{\sigma^{\Cnorm},\xi;\nu}$
of $E_{w'}(\lql)$ satisfies
\begin{equation}
 \psi_x=\psi_{\sigma^{\Cnorm}},\qquad
 \omega_{\mathrm{BP}}(x)=\nu|_{T_{\mathrm{BP}}^0},\qquad
 \nu_{\mathrm{BP}}(x)=\nu\xi\delta_B^{-1/2}.
\label{eq:classical-point-coordinate}
\end{equation}
Let $Z\subset E(\lql)$ consist of all points obtained this way, and $Z^{\mathrm{reg}}$
of those with regular dominant derived weight. We omit $\nu$ from the
subscript when $\nu=\nu_{\mathrm{alg}}(\sigma^{\Cnorm})$.

\begin{theorem}[The interior eigenvariety]\label{thm:BP-package}\leavevmode\par\nobreak
\QSPart{1} The reduced rigid space $E=\bigcup_{w\in{}^{M}W}E_w$ carries
a spherical eigensystem $\psi:\mathcal H^S\to\mathcal O(E)$
and a map $(\omega_{\mathrm{BP}},\nu_{\mathrm{BP}}):E\to\mathcal T$
over $\mathcal W$.

\QSPart{2} Each point has an affinoid neighborhood finite over a connected weight
affinoid onto which every irreducible branch surjects. Every irreducible
component of $E$ has dimension $n[F:\Q]+1$ and maps dominantly
to a connected component of $\mathcal W$.

\QSPart{3} The triple $(\omega_{\mathrm{BP}}(z),\nu_{\mathrm{BP}}(z),\psi_z)$
separates geometric points.

\QSPart{4} For every cuspidal cohomological $\sigma^{\Cnorm}$ with
$(\sigma_f^{\Cnorm,\ell})^{K^\ell}\ne0$, every upper-Borel accessible
refinement $\xi$, and every pair $(\kappa,q)$ with
$H^q_{\mathrm{coh}}(\sigma_\infty^{\Cnorm},\kappa)\ne0$, some $w'$ of length $q$ gives a
unique point $x_{\sigma^{\Cnorm},\xi;\nu(w')}\in E_{w'}(\lql)$ with
\eqref{eq:classical-point-coordinate} whose eigensystem occurs on $w'$.
\end{theorem}
\begin{proof}
The construction gives (1). Two points with the same triple have
the same weight and controlling eigenvalue. Thus they lie in a common
finite-slope chart, taking a sufficiently large cutoff and shrinking
about their weight. There the weight functions and the indicated
operators generate the algebra, proving (3).

Over a connected weight affinoid with coordinate ring $R_0$, the image algebra embeds in
$\operatorname{End}_{R_0}(\bigoplus_w \mathscr M_w)$. It is finite and torsion free
over the domain $R_0$ by \textup{(BP2)}. Hence every minimal prime lies over
$0$, so every irreducible branch surjects onto the weight affinoid.
Reduction preserves the underlying space, and every nonempty weight polydisc is Zariski dense in its connected component of $\mathcal W$.
This proves (2).

By Lemma~\ref{lem:base-point-specialized}, the eigensystem in (4) occurs on
some $w'$ in the specialized analytic interior group. Part~(b) of the lemma places it in $E_{w'}$. Uniqueness for the
given coordinates follows from (3). In particular, $E\ne\varnothing$ for
the input of Theorem~\ref{thm:QS-automorphic}, by
Proposition~\ref{prop:accessible-refinements} and Lemma~\ref{lem:coherent-degree}.
\end{proof}

\subsection{Cuspidality and density}

Let $x\in E$ have algebraic weight.
After a finite extension of $L$, take $x$ rational. We may choose
arbitrarily small reduced affinoid neighborhoods $U=\bigcup_r U_r$
of $x$, finite over a weight polydisc $W_0$, such that every
irreducible branch $U_r$ contains $x$, surjects onto $W_0$, and lies
in some $E_{w_r}$. Indeed, start with a finite chart as in
Theorem~\ref{thm:BP-package}(2) and separate the finitely many points above
$\omega_{\mathrm{BP}}(x)$ by disjoint neighborhoods. By finiteness, after
shrinking $W_0$ the preimage splits accordingly. Keep the part containing
$x$. Each branch surjects by dimension and thus contains $x$, now the only
point of that fiber. The last assertion follows from the finite closed
cover in Theorem~\ref{thm:BP-package}(1).

For $v\mid\ell$ and an unramified character $\chi$
of $T(F_v)$, write
\[
 i_{B_v}^G(\chi)\coloneqq\operatorname{Ind}_{B_v}^{G(F_v)}
                         (\chi\delta_{B_v}^{1/2})
\]
for the normalized principal series, with $\operatorname{Ind}$ denoting
unnormalized induction. Put $t_{v,\alpha}\coloneqq\alpha^\vee(\varpi_v)$.

\begin{definition}\label{def:complete-refinability}
A classical datum $(\sigma^{\Cnorm},\xi)$ is \emph{completely refinable} if $\sigma_v^{\Cnorm}$ is an irreducible unramified principal series at every $v\mid\ell$.
We use the same term for a point admitting such a datum.
\end{definition}

For such a datum every Weyl conjugate of the refinement is accessible by
Proposition~\ref{prop:accessible-refinements}. The Weyl group acts by
permuting the $t_i$ and replacing $t_i$ by $ct_i^{-1}$, hence by
signed permutations on the derived coordinates. Changing the refinement
preserves the finite automorphic representation and its spherical
Hecke eigensystem.

\begin{proposition}[Cuspidality and classical density]\label{prop:BP-cuspidality-density}\leavevmode\par\nobreak
\QSPart{1} Suppose $z\in E_w$ occurs on $w$, has regular dominant algebraic weight, and
$\lambda_z$ satisfies \eqref{eq:QS-sufficient-sss} for $w$. Then
$z=x_{\sigma^{\Cnorm},\xi}\in Z^{\mathrm{reg}}$ for a cuspidal
cohomological $\sigma^{\Cnorm}$ which is essentially discrete series
at infinity, with
\begin{equation}
 \xi_v=\lambda_{\mathrm{BP},z,v}^{\mathrm{sm}}\delta_{B_v}^{1/2}.
\label{eq:recover-refinement}
\end{equation}

\QSPart{2} For any deep open cone $\mathscr C_0$ in the regular dominant
chamber and each $r$, the completely refinable points as in \textup{(1)}
on $w_r$ with weight in $\mathscr C_0$ are Zariski dense on $U_r$ and accumulate at $x$ on that branch.
\end{proposition}
\begin{proof}
\textup{(1)} \emph{Passage to the discrete spectrum.}
Put $q\coloneqq\len(w)$, $\nu\coloneqq\nu_{z,\mathrm{alg}}$ and $\kappa\coloneqq\kappa_{z,w}$.
By \textup{(BP4)} the eigensystem occurs in $H^q(K,\kappa)$.
The inclusion \eqref{eq:interior-discrete-source} and the
eigensystem extraction of \S\ref{subsec:interior-cohomology} give a
discrete automorphic representation $\sigma^{\Cnorm}$ with
$H^q_{\mathrm{coh}}(\sigma_\infty^{\Cnorm},\kappa)\ne0$, spherical
eigensystem $\psi_z$, and smooth torus character
$\lambda_{\mathrm{BP},z}^{\mathrm{sm}}$ at finite slope.
Lemma~\ref{lem:native-Jacquet} gives \eqref{eq:recover-refinement}.

\smallskip\noindent\emph{Infinitesimal character.}
Write $\Lie\bar P_\infty=\Lie M_\C\oplus\mathfrak p^-$,
where the roots of $\mathfrak p^-$ are $-\Phi_{\mathrm{nc}}^+$.
Since $\widetilde K_\infty$ acts completely reducibly and
$\mathfrak p^-$ acts trivially on $V_\kappa$,
\[
 0\ne H^q_{\mathrm{coh}}(\sigma_\infty^{\Cnorm},\kappa)
 \simeq\Hom_{\widetilde K_\infty}
 \bigl(V_\kappa^\vee,H^q(\mathfrak p^-,\sigma_\infty^{\Cnorm})\bigr).
\]
The Levi infinitesimal character of $V_\kappa^\vee$ is represented by
\[
 -w_{0,M}\kappa+\rho_M=w(\nu+\rho)+\rho_{\mathrm{nc}},
\]
since $w_{0,M}\rho=-\rho_M+\rho_{\mathrm{nc}}$.
Casselman--Osborne \cite[Thm.~2.6 and Cor.~2.7]{CO75} adds
$\rho(\mathfrak p^-)=-\rho_{\mathrm{nc}}$ to recover the infinitesimal
character of $\sigma_\infty^{\Cnorm}$. Their theorem is stated for cohomology,
and the result agrees with \cite[Prop.~3.1.4]{Har90}.
Thus the dominant representative is $\nu+\rho$.

\smallskip\noindent\emph{Discrete series at infinity.}
Let $\Xi$ have highest weight $-w_0\nu$ and parallel scalar weight $b$.
By \S\ref{ss:normalization},
$\sigma^u\coloneqq\sigma^{\Cnorm}|\simil|^{b/2}$ has unitary central
character and belongs to the unitary discrete spectrum.
Every irreducible constituent of
$\sigma_\infty^u|_{\Sp_{2n}(F_\infty)}$ is unitary. At each real place its
infinitesimal character is the derived restriction of $\nu+\rho$.
All positive-coroot pairings are at least $2$, so this character is
strongly regular.

By Salamanca-Riba \cite[Thm.~1.8]{SR99}, each real factor is an
$A_{\mathfrak q}(\lambda)$ cohomologically induced from a character
of the Levi.
If the Levi had a root, a simple Levi coroot for a compatible positive
system would pair with $\lambda+\rho$ to give $1$, impossible in the
Weyl orbit just computed. Thus the Levi is a compact Cartan.
These modules are discrete series with cohomology in degree $d_0$
for the corresponding factor of $\Xi|_{\Sp_{2n}}$
\cite[\S\S5--6]{VoganZuckerman}. Since $\Xi$ cancels the central
character at infinity, $\sigma_\infty^{\Cnorm}$ is essentially discrete
series and $\sigma$ is L-cohomological,
with $\nu_{\mathrm{alg}}(\sigma^{\Cnorm})=\nu$.

\smallskip\noindent\emph{Cuspidality.}
Take a smooth, $\widetilde K_\infty$-finite vector $f\in\sigma^u$
fixed by a neat compact open $K_f$. For $g_f\in G(\A_{F,f})$
put $\Gamma\coloneqq\Sp_{2n}(F)\cap g_f K_f g_f^{-1}$. Then
\[
 h_\infty\longmapsto f(h_\infty g_f)
 \quad\text{belongs to }L^2(\Gamma\backslash\Sp_{2n}(F_\infty)).
\]
Indeed, pass to the finite cover \eqref{eq:central-arithmetic-cover}.
The absolute value of $f$ is constant in the central directions and
the norm-one real center modulo scalar units is compact. Restriction
intertwines the derived group action, so the displayed function generates
a finite sum of discrete series. By Wallach \cite[Thm.~4.3]{WallachCuspidal},
its constant term vanishes along every proper $F$-parabolic of $\Sp_{2n}$.

For any proper $F$-parabolic $P\subset G$, the group $P\cap\Sp_{2n}$
has the same unipotent radical $N_P$. Strong approximation gives
\[
 N_P(\A_{F,f})=N_P(F)\bigl(N_P(\A_{F,f})\cap g_fK_fg_f^{-1}\bigr).
\]
Hence the adelic constant term $f_P(h_\infty g_f)$ is a scalar multiple
of the vanishing archimedean one. The identity component of $G(F_\infty)$
is generated by the derived group and the positive real center. Taking
right translates of $f$ by representatives in $K_\infty$ of the other
components gives $f_P=0$ everywhere. Untwisting preserves cuspidality.
Now $\kappa=\kappa_{z,w}$ gives $\nu(w)=\nu$, and the eigensystem
occurs on $w$. Theorem~\ref{thm:BP-package}(3) identifies
$z=x_{\sigma^{\Cnorm},\xi}$.

\QSPart{2} \emph{Specialization of interior cohomology.}
For each $w$ among the $w_r$ put $q\coloneqq\len(w)$.
Over $W_0=\operatorname{Spa}(R_0,R_0^+)$, let $P_{w,c}\to P_w$ be the map
of perfect complexes for locally analytic cohomology with subcanonical
and canonical coefficients on the given slope chart \cite[\S\S6.7 and~6.9]{BoxerPilloni}. Thus
$\mathscr M_w=\operatorname{im}(H^q(P_{w,c})\to H^q(P_w))$.
By generic freeness, after inverting some $0\ne f_w\in R_0$, all cohomology modules of both complexes and the kernel, image and cokernel of the map in degree $q$ are free.
Put $f_0\coloneqq\prod_{w\in\{w_r\}} f_w\ne0$.
For $f_0(\eta)\ne0$, cohomology and these images therefore
commute with specialization. We obtain a Hecke-equivariant isomorphism
\begin{equation}
 \mathscr M_w\otimes_{R_0} k(\eta)
   \ \xrightarrow{\ \sim\ }
 \operatorname{im}\bigl(H^q(P_{w,c}\otimes_{R_0}^{\mathbf L}k(\eta))
       \longrightarrow H^q(P_w\otimes_{R_0}^{\mathbf L}k(\eta))\bigr).
 \label{eq:generic-interior-base-change}
\end{equation}
At any point of $E_w$ over such $\eta$, the localization of $\mathscr M_w$
is nonzero. Nakayama's lemma and the socle of the specialized module
therefore give the required eigenvector on the right.

\smallskip\noindent\emph{Density on each branch.}
The derived slopes are bounded on $U$, since the $\Phi_{v,j}$ are analytic units.
For each $v\mid\ell$ and positive root $\alpha$, choose an upper bound $B_{v,\alpha}$ for $\val(\nu_{\mathrm{BP}}(t_{v,\alpha}))$ on $U$.
Take $R$ as in Lemma~\ref{lem:common-deep-cone}, increasing it so that $f_vR>B_{v,\alpha}+f_v$ for all $v,\alpha$.
By Lemma~\ref{lem:weight-cones}(ii) we may impose \eqref{eq:common-cone-gaps} with this $R$ on a deep open subcone of $\mathscr C_0$.
Then \eqref{eq:QS-sufficient-sss} holds for every $w_r$.
Since $\omega_{\mathrm{BP}}(x)$
is algebraic, Lemma~\ref{lem:weight-cones}(i) gives a Zariski-dense set of
algebraic weights in $W_0$ in this subcone, even after excluding $f_0=0$.
Every point above these weights on $U_r$ has algebraic weight
and satisfies \textup{(1)} by \eqref{eq:generic-interior-base-change}.

\smallskip\noindent\emph{Complete refinability.}
At any such point $z=x_{\sigma^{\Cnorm},\xi}$ and for every positive root $\alpha$, \eqref{eq:classical-point-coordinate} gives
\[
 \val(\xi_v(t_{v,\alpha}))
 \le B_{v,\alpha}
 -\frac1{e_v}\sum_{y\in\Emb(v)}
   \langle\nu_{z,\mathrm{alg},y}+\rho,\alpha^\vee\rangle
 < B_{v,\alpha}-f_v R < -f_v.
\]
Indeed $\delta_{B_v}^{-1/2}$ contributes the $\rho$-term,
$\#\Emb(v)=e_vf_v$, and every positive coroot is a nonzero nonnegative integral combination of simple coroots.

The valuation of $\xi_v$ thus lies in the open antidominant chamber, so the Weyl stabilizer of $\xi_v$ is trivial.
Moreover $\xi_v(t_{v,\alpha})\ne q_v^{\pm1}$ for every positive root.
Casselman's criterion for a regular unramified character of a split group \cite[Thm.~3.1 and Prop.~3.5(b)]{Cas80} gives the irreducibility of $i_{B_v}^G(\xi_v)$.
Since the torus is abelian, the character $\xi_v$ is a quotient of the finite-length normalized Jacquet module in which it occurs.
Frobenius reciprocity embeds $\sigma_v^{\Cnorm}$ into $i_{B_v}^G(\xi_v)$, hence identifies them.

\smallskip\noindent\emph{Conclusion.}
These points are dense since a proper closed analytic subset of $U_r$
has lower dimension and hence has proper closed image under the finite
map to $W_0$. Repeating the argument on the part of each branch over
arbitrarily small polydiscs about $\omega_{\mathrm{BP}}(x)$ proves
accumulation at $x$.
\end{proof}

\begin{remark}[Interior realization]\label{rem:interior-realized}
Membership in $E_w$ alone does not give an eigenvector in the
specialized group \eqref{eq:specialized-analytic-interior}, since the
surjection in \textup{(BP2)} may have a kernel. At the initial classical
point and after each change of refinement we use
Lemma~\ref{lem:base-point-specialized}(a). At the auxiliary points we use
\eqref{eq:generic-interior-base-change}.
\end{remark}

\subsection{Uniform congruences for the integral spherical Hecke algebra}

Integrality on a Zariski-dense set of classical points alone does not bound
the spectral norm. We pass to Hansen's overconvergent Betti cohomology
\cite{Han17}, where integral Borel--Serre complexes give a common lattice
for all tame double cosets. We then transfer the bound to every rigid
point of a coherent eigenvariety chart.

Fix $x\in E(\lql)$ of algebraic weight and work over a finite
extension of $L$ making $x$ rational, still denoted by $L$.
Take a chart $U=\operatorname{Spa}(A,A_U^+)$ through $x$, finite over
a weight polydisc $W_0=\operatorname{Spa}(R_0,R_0^+)$, as above.
We record the inputs from Hansen with our levels and normalizations.

\QSPart{H1} \emph{Level and weights} \cite[\S\S1.1 and~2]{Han17}.
For $\Res_{F/\Q}\GSp_{2n}$ Hansen uses the restriction of scalars of
the split models over $\mathcal O_{F_v}$. His level at $\ell$ is
\[
\begin{aligned}
 I_{\mathrm H}
 &\coloneqq\prod_{v\mid\ell}
 \{g\in G(\mathcal O_{F_v}):g\bmod\ell\in
               B(\mathcal O_{F_v}/\ell\mathcal O_{F_v})\}\\
 &=\prod_{v\mid\ell}\bar N_v(\ell\mathcal O_{F_v})
                  T(\mathcal O_{F_v})N_v(\mathcal O_{F_v})
 =K_{\ell,1,0}^{\mathrm{BP}}
\end{aligned}
\]
by \eqref{eq:native-factorization}. This can be smaller than the
Iwahori at a ramified place. Order the negative roots and choose a
$\mathbb Z_\ell$-basis of each $\mathcal O_{F_v}$. The product of the
root maps on $\ell^s\mathcal O_{F_v}$ then identifies
$\prod_{v\mid\ell}\bar N_v(\ell^s\mathcal O_{F_v})$ analytically
with $\mathbb Z_\ell^{n^2[F:\Q]}$ for each $s\ge1$. Increasing $s$
by one subdivides each ball into its residue classes modulo $\ell$.

Hansen's weight space $\mathcal W_{\mathrm H,K^\ell}$ parametrizes
continuous characters of $T_\ell^0$ trivial on the closure of the
projection of $Z_1\coloneqq Z(G_{\Q})(\Q)\cap K^\ell I_{\mathrm H}$.
By Lemma~\ref{lem:central-descent-Gstar}(i) this closure lies in the
kernel of $q_T:T_\ell^0\twoheadrightarrow(T_\ell^c)^0$.
Since $w_0$ fixes the center, we have a map
\[
 \vartheta_{\mathrm H}:\mathcal W\longrightarrow\mathcal W_{\mathrm H,K^\ell},
 \qquad \eta\longmapsto q_T^*\bigl((w_0(\eta|_{(T_\ell^c)^0}))^{-1}\bigr).
\]
It sends an algebraic $\nu$ to $\lambda\coloneqq-w_0\nu$.

\QSPart{H2} \emph{Slope decomposition}
\cite[\S2.2, Props.~2.3.3--2.3.4 and~3.1.5]{Han17}.
Choose regular dominant integral derived cocharacters $\eta_v$ with
$\langle\alpha,\eta_v\rangle\ge e_v$ for all positive roots. Put
\[
 t_+\coloneqq(\eta_v(\varpi_v))_{v\mid\ell},\qquad
 t_-\coloneqq w_0t_+w_0^{-1}=t_+^{-1},\qquad
 \alpha_V\coloneqq\nu_{\mathrm{BP}}(t_+)\in A^\times .
\]
With the splitting defined by the same uniformizers, $t_-$ belongs to
Hansen's controlling monoid $\Lambda^+$. Conjugation by $t_-$ sends
$\bar N_v(\ell^s\mathcal O_{F_v})$ into
$\bar N_v(\ell^{s+1}\mathcal O_{F_v})$ at every $v$.
Thus the operator $V\coloneqq[I_{\mathrm H}t_-I_{\mathrm H}]$
acts compactly on the Banach complexes of \cite[\S3.1]{Han17}.
We need no inverse in the full Hecke algebra at this level.

Choose a rational $h_0\ge0$ strictly above $\sup_U\val(\alpha_V)$
and outside the slopes of $V$ on the total Betti complex at
$\vartheta_{\mathrm H}(\omega_{\mathrm{BP}}(x))$. There is an
affinoid neighborhood $\Omega$ of this weight for which $(V,\Omega,h_0)$
is a slope datum. Shrink $W_0$ and $U$ so that
$\vartheta_{\mathrm H}(W_0)\subset\Omega$. Write
$R_{\mathrm H}\coloneqq\mathcal O(\Omega)$ and put
\[
 M_{\mathrm B}\coloneqq H^*(K^\ell,\mathcal D_\Omega)_{\le h_0},
 \qquad B_\lambda^*\coloneqq H^*(K^\ell,\mathcal D_\lambda)_{\le h_0}
 \quad(\lambda\in\Omega).
\]
Then $M_{\mathrm B}$ is finite over $R_{\mathrm H}$.
For each rigid $\lambda$, one may compute $B_\lambda^*$ using the
slope-$\le h_0$ subcomplex of the Banach distributions
$\mathbf D_\lambda^s$ for any sufficiently large $s$.

\QSPart{H3} \emph{Algebraic weights}
\cite[Prop.~3.2.1, Def.~3.2.4 and Thm.~3.2.5]{Han17}.
For dominant algebraic $\lambda\in\Omega$ and $w\cdot\lambda\coloneqq
w(\lambda+\rho)-\rho$, the small slope condition is
\begin{equation}
 h_0<\min_{w\ne1}\val\bigl((w\cdot\lambda)(t_-)/\lambda(t_-)\bigr).
\label{eq:Betti-small-slope}
\end{equation}
Under \eqref{eq:Betti-small-slope}, every $\mathcal H^S[V]$-eigensystem
of slope $\le h_0$ in Betti cohomology of level $K^\ell I_{\mathrm H}$ with
coefficient of highest weight $\lambda$ occurs in $B_\lambda^*$.
Here $V$ acts on classical cohomology by
$\lambda(t_-)^{-1}[I_{\mathrm H}t_-I_{\mathrm H}]$.

Indeed, the finite-order factor of the weight is trivial, so we may
apply the control theorem at depth one, independently of $s$ in
\textup{(H2)}. Put
$R_\ell\coloneqq\prod_{v\mid\ell}(\mathcal O_{F_v}/\ell\mathcal O_{F_v})$.
Inside $I_{\mathrm H}$ Hansen defines $I_0^1$ and $I_1^1$ by reduction
modulo $\ell$ into $\bar B$ and $\bar N$, respectively
\cite[\S2, p.~12]{Han17}. Since $I_{\mathrm H}$ reduces into $B$,
\[
 I_1^1=\ker(I_{\mathrm H}\to B(R_\ell)),\qquad
 I_0^1/I_1^1\simeq T(R_\ell).
\]
By \cite[Thm.~3.2.5]{Han17}, $B_\lambda^*$ identifies with the
$I_0^1/I_1^1$-invariants in slope $\le h_0$ at level $K^\ell I_1^1$.
Pullback from level $K^\ell I_{\mathrm H}$ lands in the invariants
and is injective by trace in characteristic zero.

Pullback commutes with tame Hecke operators. To check $V$, put
$\bar N_1\coloneqq\prod_{v\mid\ell}\bar N_v(\ell\mathcal O_{F_v})$.
For $D=I_{\mathrm H}$ or $I_1^1$, the Iwahori factorization and
\textup{(H2)} give
\[
 D t_- D=
 \coprod_{\bar n\in\bar N_1/(t_-\bar N_1t_-^{-1})}\bar n t_-D .
\]
Thus the same sum of translates, scaled by $\lambda(t_-)^{-1}$,
acts at both levels.

\QSPart{H4} \emph{Specialization of eigensystems}
\cite[Thms.~3.3.1 and~4.3.3]{Han17}.
Let $\mathscr H\coloneqq R_{\mathrm H}\otimes_L\mathcal H^S[V]$,
where $V$ is a formal variable acting by the controlling operator.
At a rigid weight $\lambda\in\Omega$, a character of $\mathscr H$
above $\lambda$ occurs in $B_\lambda^*$ exactly when it kills
$\operatorname{Ann}_{\mathscr H}M_{\mathrm B}$. Equivalently, the
localization of $M_{\mathrm B}$ at its kernel is nonzero, since
$M_{\mathrm B}$ is finite over $\mathscr H$.

This is the argument of \cite[proof of Thm.~4.3.3]{Han17} applied to $\mathscr H$.
The Tor spectral sequence is equivariant for each tame double coset by functoriality of the cochain maps in \cite[\S2.1]{Han17}.
This includes a spherical operator at $v\notin S$ even if another place over the same rational prime belongs to $S$.

Localize the spectral sequence at the kernel of the character.
If the localization of $M_{\mathrm B}$ vanishes, the entire second page vanishes.
Otherwise the highest nonzero localized cohomology group has nonzero fiber by Nakayama's lemma.
This term in column zero survives, since all incoming differentials start in higher rows and there are no outgoing differentials.

\begin{lemma}[Integrality in Betti cohomology]\label{lem:betti-integral}
For every rigid $\lambda\in\Omega$, all eigenvalues of every
$h\in\mathcal H^S_{\mathcal O}$ on $B_\lambda^*$ are integral.
\end{lemma}
\begin{proof}
Take $\lambda$ rational over a finite extension $L'/L$ and $s$
as in \textup{(H2)}. For the Banach distribution module
$\mathbf D_\lambda^s$ in \cite[\S2.2]{Han17},
choose an $I_{\mathrm H}$-stable open bounded lattice. Indeed, on the
Banach space of $s$-locally analytic functions one may take the supremum
of the translates of the norm under the compact group $I_{\mathrm H}$.
Continuity makes this an equivalent invariant norm, and its dual unit ball
gives the desired lattice. Put
$C_s^\bullet\coloneqq C^\bullet(K^\ell,\mathbf D_\lambda^s)$.
Then
$H^j(C_{s,\le h_0}^\bullet)\simeq B_\lambda^j$.

Use the integral Borel--Serre resolutions of \cite[\S2.1]{Han17} for
the arithmetic groups modulo $Z_1$. This central subgroup is independent
of the component and acts trivially by \textup{(H1)}. The quotients
are torsion-free by neatness. Choose component representatives
with $\ell$-component $1$ by weak approximation for $\GSp_{2n}$.
In the resulting finite sums of copies of the distribution module, the
lattice defines a subcomplex $C_s^{\bullet,+}$.
For an unnormalized tame double coset the correspondence maps on
integral chains have integral coefficients, and the translations on
coefficients have $\ell$-components in $I_{\mathrm H}$.
Thus each operator has a representative preserving this subcomplex.
The operators commute with $V$ on cohomology, so the slope-$\le h_0$ projection there is Hecke-equivariant.
Indeed, the slope polynomial annihilates the slope-$\le h_0$ summand and acts invertibly on its complement.

It follows that every operator in $\mathcal H^S_{\mathcal O}$ preserves
\[
 \mathscr L^j\coloneqq\operatorname{im}\!\left(
 H^j(C_s^{\bullet,+})\longrightarrow H^j(C_{s,\le h_0}^\bullet)\right).
\]
This image is bounded by continuity of the slope-$\le h_0$ projection on
cochains and finite dimensionality of the projected complex.
It spans over $L'$, since multiplying finitely many cocycles representing
a basis by a common power of $\ell$ makes them integral.
Thus $\mathscr L^j$ is a lattice, proving integrality of all tame spherical
eigenvalues at $\lambda$.
\end{proof}

Write $A^\circ$ for the ring of power-bounded elements of $A$.
For $N\ge1$ put
\[
 U_N(x)\coloneqq
 \{z\in U:|\psi_z(h)-\psi_x(h)|_\ell\le\ell^{-N}
                    \text{ for every }h\in\mathcal H^S_{\mathcal O}\}.
\]

\begin{lemma}[Uniform Hecke congruences]\label{lem:integral-hecke-chart}\leavevmode\par\nobreak
\QSPart{i} After shrinking $U$ and $W_0$ about $x$ and its weight,
$A^\circ$ is Noetherian and
\begin{equation}
                 \psi(\mathcal H^S_{\mathcal O})\subset A^\circ.
\label{eq:integral-Hecke-bounded}
\end{equation}

\QSPart{ii} Finitely many $h_i\in\mathcal H^S_{\mathcal O}$
suffice to define $U_N(x)$ simultaneously for all $N\ge1$.
In particular, each $U_N(x)$ is a rational neighborhood of $x$.
\end{lemma}
\begin{proof}
\emph{Comparison at classical points.}
For the Zariski-dense points $z=x_{\sigma^{\Cnorm},\xi}$ of
Proposition~\ref{prop:BP-cuspidality-density}(2), write
$\nu\coloneqq\nu_{z,\mathrm{alg}}$ and $\lambda\coloneqq-w_0\nu$.
We may require arbitrarily large gaps in \eqref{eq:common-cone-gaps}.
This ensures \eqref{eq:Betti-small-slope}. Indeed, with
$\eta_{\mathrm{val}}\coloneqq
((\eta_v/e_v)_{y\in\Emb(v)})_{v\mid\ell}$ we have
\[
 \val\bigl((w\cdot\lambda)(t_-)/\lambda(t_-)\bigr)
 =\langle\lambda+\rho-w(\lambda+\rho),\eta_{\mathrm{val}}\rangle .
\]
Each simple root pairs with $\eta_{\mathrm{val}}$ to give at least $1$,
and $\lambda$ and $\nu$ have the same derived restriction. Apply
Lemma~\ref{lem:root-support}.

Hansen's archimedean subgroup is
$K_\infty^0 Z(G_\R)(\R)^0=\widetilde K_\infty$ by \S\ref{ss:normalization}.
Let $b$ be the scalar weight of $\lambda$.
In the cuspidal decomposition of \cite[Prop.~3.2.1]{Han17}, multiply forms in $\sigma^u=\sigma^{\Cnorm}|\simil|^{b/2}$ by $|\simil|^{-b/2}$.
This cancels the scalar action of the coefficient at infinity and leaves the derived cochains unchanged.
For $g_f\in G(\A_{F,f})$ the resulting finite action is
$|\simil(g_f)|_f^{-b/2}\sigma^u_f(g_f)=\sigma_f^{\Cnorm}(g_f)$.
We thus obtain $(\sigma_f^{\Cnorm})^{K^\ell I_{\mathrm H}}$ in Betti cohomology.

At each $v\mid\ell$, conjugation
by $w_0$ carries the normalized upper Jacquet character $\xi_v$ to the lower
Jacquet character $w_0\xi_v$. At the \emph{fixed} level $I_{\mathrm H,v}$
apply the minus case of \cite[Prop.~4.3.1]{BoxerPilloni}. Projection gives
\[
 \bigl((\sigma_v^{\Cnorm})^{I_{\mathrm H,v}}\bigr)^{-,\mathrm{fs}}
   \simeq ((\sigma_v^{\Cnorm})_{\bar N_v})^{T(\mathcal O_{F_v})}.
\]
As in Lemma~\ref{lem:native-Jacquet}, the index of the contracted lower
unipotent subgroup is $\delta_{\bar B_v}(t_{-,v})^{-1}$.
Thus the unnormalized double coset has eigenvalue
$(w_0\xi_v)(t_{-,v})\delta_{\bar B_v}(t_{-,v})^{-1/2}$.
In weight $\lambda$, Hansen's star action
\cite[\S3.2, before Def.~3.2.3]{Han17} gives
\begin{equation}
 \lambda(t_-)^{-1}(w_0\xi)(t_-)\delta_{\bar B}(t_-)^{-1/2}
   =\nu(t_+)\xi(t_+)\delta_B(t_+)^{-1/2}
   =\alpha_V(z).
\label{eq:Betti-BP-compact-dictionary}
\end{equation}

As $\val(\alpha_V(z))<h_0$, \textup{(H3)} realizes
$(\psi_z,\alpha_V(z))$ on $B_\lambda^*$.

\smallskip\noindent\emph{Transfer to the chart.}
View $A$ as an $R_{\mathrm H}$-algebra via
$U\to W_0\xrightarrow{\vartheta_{\mathrm H}}\Omega$.
By \textup{(H4)} the annihilator of $M_{\mathrm B}$ vanishes at the
dense set just considered. Since $U$ is reduced we obtain a map
\begin{equation}
 \mathscr H/\operatorname{Ann}_{\mathscr H}M_{\mathrm B}
      \longrightarrow A,\qquad
      h\longmapsto\psi(h)\ (h\in\mathcal H^S),\qquad V\longmapsto\alpha_V .
\label{eq:Betti-to-BP-Hecke-algebra}
\end{equation}
For each rigid $z\in U$, apply \textup{(H4)} to the character given
by evaluating \eqref{eq:Betti-to-BP-Hecke-algebra} at $z$.
Its eigenvalues occur in
$B_{\vartheta_{\mathrm H}(\omega_{\mathrm{BP}}(z))}^*$,
after a finite scalar extension if necessary. By
Lemma~\ref{lem:betti-integral} we have $|\psi_z(h)|_\ell\le1$ for
each $h\in\mathcal H^S_{\mathcal O}$.
The spectral norm formula gives
\eqref{eq:integral-Hecke-bounded}. Since $A$ is reduced, the spectral
and affinoid norms are equivalent. For a Noetherian ring of definition
$A_0\subset A$ we therefore have
$A_0\subset A^\circ\subset\ell^{-r}A_0$ for some $r\ge0$.
Thus $A^\circ$ is finite over $A_0$, proving \textup{(i)}.

For \textup{(ii)}, the differences $\psi(h)-\psi_x(h)$ for
$h\in\mathcal H^S_{\mathcal O}$ lie in $A^\circ$ by \textup{(i)}.
By Noetherianity, finitely many of them, say
$f_i\coloneqq\psi(h_i)-\psi_x(h_i)$, generate the same ideal.
Writing each difference as an $A^\circ$-linear combination of the $f_i$
gives $|\psi_z(h)-\psi_x(h)|_\ell\le\max_i|f_i(z)|_\ell$, as required.
\end{proof}

\section{Slope signs via successive simple reflections}
\label{sec:taibi-quasisplit}

We first deform a classical point to a weight deep in the dominant chamber while keeping its
slopes fixed. We then change the refinement at one place by a simple
reflection. The main point of Theorem~\ref{thm:QS-simple-reflection} is
that the new eigensystem occurs at the same dominant weight. The interior
slope bound restricts the possible strata, and the coherent degree
determines the stratum once we choose suitable archimedean constituents.

Iterating these two steps gives the signs in
Proposition~\ref{prop:successive-slope-signs}. We work on the whole
eigenvariety $E$ of Theorem~\ref{thm:BP-package}.
The component, stratum and coherent degree may vary. We keep $K^\ell$
and $S$ fixed throughout.

\subsection{Local data and refinements}
\label{subsec:local-data}

Fix $\nu\in X^*(T^c)$ and an accessible refinement $\xi$.
Write $\varsigma_v(\xi)$ for the slope vector of
$\nu\xi\delta_B^{-1/2}$ in the coordinates of \S\ref{subsec:weights},
suppressing $\nu$ when it is clear. At a classical point
$x=x_{\tau^{\Cnorm},\xi;\nu}$ this is $\varsigma_v(x)$ by
\eqref{eq:classical-point-coordinate}.

For $v\mid\ell$, $y\in\Emb(v)$ and $1\le j\le n$, put
\begin{equation}
 h_{v,y,j}\coloneqq\nu_{n+1-j,y}+j,\qquad
 \mathbf h_y\coloneqq(h_{v,y,1},\ldots,h_{v,y,n}).
 \label{eq:HT-weights}
\end{equation}
Thus $\mathbf h_y$ is the derived part of $\nu_y+\rho$ in reverse
order. Define
\begin{equation}
 \alpha_{v,j}\coloneqq\xi_v(u_{v,n+1-j}).
 \label{eq:alpha-normalization}
\end{equation}
Extend to $I_n$ by $h_{v,y,0}\coloneqq0$, $h_{v,y,-j}\coloneqq-h_{v,y,j}$,
$\alpha_{v,0}\coloneqq1$ and $\alpha_{v,-j}\coloneqq\alpha_{v,j}^{-1}$.
For dominant $\nu$ the $h_{v,y,j}$ increase strictly with $j$.
Put
\[
 H_{v,j}\coloneqq\frac1{e_v}\sum_{y\in\Emb(v)}h_{v,y,j},\qquad
 H_v\coloneqq(H_{v,1},\ldots,H_{v,n})=P(\nu+\rho)_v.
\]
For $j>0$ the factor $\delta_{B_v}^{-1/2}(u_{v,n+1-j})=q_v^j$
contributes $f_vj$ to the slope. This is exactly the contribution
of $\rho$ to $H_{v,j}$ since $\#\Emb(v)=e_vf_v$. Hence
\begin{equation}
 \varsigma_{v,j}(\xi)=\val(\alpha_{v,j})+H_{v,j}
 \qquad(j\in I_n)
 \label{eq:slope-identities}
\end{equation}
for every algebraic $\nu$, including nondominant weights.

At $x=x_{\tau^{\Cnorm},\xi;\nu}$ we write $h_{v,y,j}(x)$,
$H_{v,j}(x)$ and $\alpha_{v,j}(x)$ for these quantities.
The crystalline interpretation enters only in
Proposition~\ref{prop:crystalline-data}.

\subsection{Density with prescribed slopes and Hecke congruences}
\label{subsec:density}

Fix $x\in E(\lql)$ of algebraic weight
and an integer $N\ge1$. Enlarge $L$ to make $x$ rational and let
$U_N(x)$ be the neighborhood of Lemma~\ref{lem:integral-hecke-chart}.
Let $\mathscr C_0$ be a deep open cone in the regular dominant
chamber and $\mathcal H_{\mathrm{ex}}$ a finite set of proper affine
hyperplanes in the derived weight space.

\begin{corollary}[Deformation at fixed slopes]\label{cor:dense-classical}
There is a reduced affinoid neighborhood $V\subset U_N(x)$ of $x$
as in Proposition~\ref{prop:BP-cuspidality-density}(2), with
\[
 \varsigma_v(z)=\varsigma_v(x),\qquad
 |\psi_z(h)-\psi_x(h)|_\ell\le\ell^{-N}
 \quad(z\in V,\ v\mid\ell,\ h\in\mathcal H^S_{\mathcal O}).
\]
On each irreducible branch of $V$ through $x$, the completely
refinable points $z=x_{\sigma^{\Cnorm},\xi}\in Z^{\mathrm{reg}}$
with $\sigma_\infty^{\Cnorm}$ essentially discrete series and weight
$\nu_{\mathrm{alg}}(\sigma^{\Cnorm})$ in
$\mathscr C_0\setminus\bigcup_{H\in\mathcal H_{\mathrm{ex}}}H$
are Zariski dense and accumulate at $x$.
\end{corollary}
\begin{proof}
Inside $U_N(x)$ impose the finitely many inequalities
\[
 \left|\frac{\Phi_{v,j}}{\Phi_{v,j}(x)}-1\right|_\ell\le\ell^{-1}
 \qquad(v\mid\ell,\ 1\le j\le n)
\]
and take $V$ as in Proposition~\ref{prop:BP-cuspidality-density}(2),
with all branches through $x$. This gives the slope equalities and
Hecke congruences.
By Lemma~\ref{lem:weight-cones}(ii) a deep open subcone of $\mathscr C_0$ avoids the prescribed hyperplanes.
Apply Proposition~\ref{prop:BP-cuspidality-density}(2) on each branch of $V$ with this subcone.
\end{proof}

\subsection{Slopes and the weight on a Bruhat stratum}
\label{subsec:Weyl-slopes}

Write $\epsilon_1,\ldots,\epsilon_n$ for the ascending coordinate basis.
The simple roots of type $C_n$ are
\[
 \beta_0\coloneqq2\epsilon_1,\qquad
 \beta_r\coloneqq\epsilon_{r+1}-\epsilon_r\quad(1\le r<n).
\]
The corresponding reflections $s_0,s_r$ negate the first coordinate
and exchange coordinates $r,r+1$, respectively.
The positive root cone is
\begin{equation}
 \mathcal P\coloneqq
 \left\{b\in\R^n:\sum_{j=k}^n b_j\ge0\quad(1\le k\le n)\right\},
 \label{eq:native-positive-cone}
\end{equation}
by the expansion
\begin{equation}
 b=\frac12\left(\sum_{j=1}^n b_j\right)\beta_0
       +\sum_{r=1}^{n-1}\left(\sum_{j=r+1}^n b_j\right)\beta_r.
 \label{eq:root-coefficients}
\end{equation}

\begin{lemma}\label{lem:native-positive-cone}
At every locally algebraic point of $E$ whose eigensystem occurs on some stratum, we have
$\varsigma_v\in\mathcal P$ for all $v\mid\ell$.
\end{lemma}
\begin{proof}
For $1\le r\le n$ we have $u_{v,1}\cdots u_{v,r}\in T_{v,\mathrm{BP}}^+$.
Applying \textup{(BP5)} to this element gives
\[
 0\le\val\bigl(\nu_{\mathrm{BP}}(u_{v,1}\cdots u_{v,r})\bigr)
       =\sum_{j=n+1-r}^n \varsigma_{v,j}.
\]
\end{proof}

Now fix a regular dominant, cuspidal, completely refinable datum
$(\tau^{\Cnorm},\xi)$ as in Theorem~\ref{thm:QS-simple-reflection}.
By the discrete-series calculation \cite[Example~4.4.13]{Har90},
$\tau^{\Cnorm}$ is cohomological for the coefficient of highest
weight $-w_0\nu_{\mathrm{alg}}$.
Write $\varsigma_{v'}\coloneqq\varsigma_{v'}(\xi)$ for the initial
slopes at $\nu=\nu_{\mathrm{alg}}$.
Fix a simple reflection $s$ at $v\mid\ell$ and put $s_v\coloneqq s$,
$s_{v'}\coloneqq1$ for $v'\ne v$.
Choose a coherent realization $w=(w_y)\in{}^MW$ of
$\tau^{\Cnorm}$ in coefficient $\kappa_w$ of \eqref{eq:weight-shift}
and degree $\len(w)$. By Proposition~\ref{prop:accessible-refinements}
we may use the refinement $(s_{v'}\xi_{v'})_{v'\mid\ell}$ in that
realization.

Apply Lemma~\ref{lem:base-point-specialized} to this refinement.
Denote the resulting stratum, weight and slopes by $w'$,
$\nu'_{\mathrm{alg}}$ and $\varsigma'_{v'}$, respectively, and set
$g_y\coloneqq(w'_y)^{-1}w_y$.

\begin{lemma}\label{lem:actual-stratum-slopes}
The degree and weight satisfy
\begin{equation}
 \sum_y\len(w'_y)=\sum_y\len(w_y),
 \qquad
 \nu'_{\mathrm{alg},y}+\rho
       =g_y(\nu_{\mathrm{alg},y}+\rho).
 \label{eq:actual-degree-weight}
\end{equation}
At every place $v'\mid\ell$ we have
\begin{equation}
 \varsigma'_{v'}=s_{v'}\varsigma_{v'}+\frac1{e_{v'}}\sum_{y\in\Emb(v')}
                     (g_y\mathbf h_y-s_{v'}\mathbf h_y).
 \label{eq:actual-stratum-E}
\end{equation}
\end{lemma}
\begin{proof}
Lemma~\ref{lem:base-point-specialized} gives $\len(w')=\len(w)$.
Since the coherent coefficient is unchanged, \eqref{eq:weight-shift}
gives
\[
 w'_y(\nu'_{\mathrm{alg},y}+\rho)
 =-w_{0,M}(\kappa_{w,y}+\rho)
 =w_y(\nu_{\mathrm{alg},y}+\rho).
\]
By \eqref{eq:slope-identities} the derived valuation vector of the
refinement changes from $\varsigma_{v'}-H_{v'}$ to
$s_{v'}(\varsigma_{v'}-H_{v'})$. The factor
$\nu'_{\mathrm{alg}}\delta_B^{-1/2}$ adds
$e_{v'}^{-1}\sum_{y\in\Emb(v')}g_y\mathbf h_y$
by the same identity at $\nu=\nu'_{\mathrm{alg}}$, proving
\eqref{eq:actual-stratum-E} even when this weight is nondominant.
\end{proof}

\subsection{Complementary coherent realizations}
\label{subsec:complementary-realizations}

The full group $\Res_{F/\Q}\GSp_{2n}$ allows us to choose between
two constituents independently at each real embedding.
Write ${}^MW_1$ for the Kostant
representatives at one real place, and recall
$c(w)=w_{0,M}ww_0$ and $\len(c(w))=d_0-\len(w)$ there.

Let $\pi^{\Cnorm}$ be cuspidal on $G(\A_F)$, with essentially
discrete series at infinity and regular dominant infinitesimal character
$\nu_y^+\coloneqq\nu_{\mathrm{alg},y}+\rho$ at each real embedding
$y$, where $\nu_{\mathrm{alg}}\in X^*(T^c)$.
Use the diagonal Cartan of $U(n)$ and the compact positive roots of $M$.
For $w_y\in{}^MW_1$, let $D_{w_y}$ denote the essentially
discrete series of $G(\R)^+\coloneqq\{g:\simil(g)>0\}$ with
compact-dominant Harish--Chandra parameter $w_y\nu_y^+$.
For $u=(u_y)\in{}^MW$ put
\[
 \kappa_{u,y}\coloneqq-w_{0,M}u_y\nu_y^+-\rho,\qquad
 \len(u)=\sum_{y:F\hookrightarrow\R}\len(u_y).
\]
By Lemma~\ref{lem:weyl-kappa}(ii), $\kappa_u\in X^*(T^c)^{M,+}$
and its central restriction is independent of $u$.

\begin{lemma}[Complementary coherent types]\label{lem:complementary-types}
Suppose that $D_{w_y}$ occurs in the restriction of
$\pi^{\Cnorm}_y$ to $G(\R)^+$ at each $y$.

\QSPart{i} The constituent $D_{c(w_y)}$ occurs in the same restriction.

\QSPart{ii} Every $u=(u_y)_y$ with $u_y\in\{w_y,c(w_y)\}$ is a
coherent realization of $\pi^{\Cnorm}$.
\end{lemma}
\begin{proof}
\textup{(i)} Work at one real place and suppress $y$ in the weights.
The element $\jmath\coloneqq\diag(I_n,-I_n)$
has similitude $-1$, acts by inversion on the diagonal Cartan of
$U(n)$ and fixes the scalar center. It thus acts on parameters by
$w_0$. Restoring compact dominance gives
\[
 w_{0,M}w_0w\nu^+=w_{0,M}ww_0\nu^+=c(w)\nu^+.
\]
Thus $\pi_y^{\Cnorm}(\jmath)$ carries $D_w$ to a copy
of $D_{c(w)}$ in the same restriction.

\QSPart{ii} We check the degree using the convention of
\cite[Thm.~3.4 and Example~4.4.13]{Har90}. In that theorem the
representation in the cohomology is the contragredient of the discrete
series indexed by the parameter. Here $D_u^\vee$ has compact-dominant
parameter
\[
 -w_{0,M}u\nu^+=c(u)(-w_0\nu^+)=\kappa_u+\rho.
\]
Since $-w_0\nu^+$ is regular dominant, the number of positive
noncompact roots pairing positively with this parameter is
$d_0-\len(c(u))=\len(u)$. Indeed, $c(u)^{-1}$ sends all compact
positive roots to positive roots. Harris's formula therefore gives
one-dimensional coherent cohomology for $D_u$ in coefficient
$\kappa_u$ and degree $\len(u)$. The scalar character is canceled
by that of the coefficient, so the same calculation applies to
essentially discrete series.

Since $\widetilde K_\infty\subset\prod_y G(\R)^+$, we may restrict
$\pi_\infty^{\Cnorm}$ to this product. By \textup{(i)} the restriction
contains $\bigotimes_y D_{u_y}$ as a summand for every such $u$.
The K\"unneth formula now gives
$H^{\len(u)}_{\mathrm{coh}}(\pi_\infty^{\Cnorm},\kappa_u)\ne0$.
\end{proof}

Fix a simple reflection $s$ at $v\mid\ell$.
For a coherent realization $w=(w_y)$, condition~\eqref{eq:sign-intro} asks that some
$\varepsilon\in\{1,-1\}$ satisfies
\begin{equation}
 w_y s\in{}^MW_1
       \ \Longrightarrow\
 \len(w_y s)-\len(w_y)=\varepsilon
 \qquad(y\in\Emb(v)).
 \label{eq:local-coherent-ascent}
\end{equation}

\begin{lemma}\label{lem:choose-ascent}
For either prescribed sign $\varepsilon$, a realization satisfying
\eqref{eq:local-coherent-ascent} exists. If $F_v=\Q_\ell$,
every coherent realization satisfies~\eqref{eq:local-coherent-ascent} for some sign.
\end{lemma}
\begin{proof}
At each real place choose a constituent $D_{w_y}$ as in Lemma~\ref{lem:complementary-types}.
At one embedding abbreviate $w_y$ to $w$. By Lemma~\ref{lem:weyl-kappa}(i),
$c(w)s=c(ws)$, so $ws$ and $c(w)s$ either both belong to
${}^MW_1$ or both lie outside it. In the former case
\begin{equation}
 \len(c(w)s)-\len(c(w))=-(\len(ws)-\len(w))\in\{1,-1\}.
 \label{eq:chosen-ascent}
\end{equation}
We may therefore choose $w$ or $c(w)$ independently at each
embedding by Lemma~\ref{lem:complementary-types}. For a single embedding
the sign condition is automatic.
\end{proof}

\subsection{Occurrence at the dominant weight after one reflection}
\label{subsec:simple-occurrence}
\begin{proof}[Proof of Theorem~\ref{thm:QS-simple-reflection}]
Write $s=s_r$ in the ascending coordinates of \S\ref{subsec:Weyl-slopes}.
Since $s_{v'}$ acts by a signed permutation, each entry of $s_{v'}\varsigma_{v'}$ has absolute value at most $M_0$.
By~\eqref{eq:root-coefficients}, the absolute values of the simple-root coefficients are therefore bounded by $C_0\coloneqq nM_0$.
Thus the bound in \S\ref{s:intro} gives
\begin{equation}
 C_0-R/e_{v'}\le0\qquad(v'\mid\ell).
 \label{eq:simple-occurrence-bound}
\end{equation}
The depth hypothesis is
$\langle\mathbf h_y,\beta_b^\vee\rangle>R$ for every
$y$ and every $0\le b<n$.

Fix a coherent realization $w$ satisfying \eqref{eq:local-coherent-ascent}.
By Proposition~\ref{prop:accessible-refinements} the reflected refinement
$(s_{v'}\xi_{v'})_{v'\mid\ell}$ is accessible.
Apply Lemma~\ref{lem:base-point-specialized} to $\tau^{\Cnorm}$ with
this refinement and $(\kappa_w,\len(w))$, using the notation of
Lemma~\ref{lem:actual-stratum-slopes}.
Since the eigensystem occurs on $w'$, we have $\varsigma'_{v'}\in\mathcal P$ for every $v'\mid\ell$
by Lemma~\ref{lem:native-positive-cone}.

\emph{The slope restriction.}
For $g_y=(w'_y)^{-1}w_y$, rewrite
\eqref{eq:actual-stratum-E} as
\begin{equation}
 \varsigma'_{v'}=s_{v'}\varsigma_{v'}+\frac1{e_{v'}}\sum_{y\in\Emb(v')}
 \bigl[(\mathbf h_y-s_{v'}\mathbf h_y)
       -(\mathbf h_y-g_y\mathbf h_y)\bigr].
 \label{eq:actual-stratum-losses}
\end{equation}
At $v'=v$ the first difference in brackets is a multiple of
$\beta_r$. All simple-root coefficients of the second difference are
nonnegative by Lemma~\ref{lem:root-support}. If any
$g_y\notin\{1,s\}$ above $v$, that lemma gives a coefficient
outside $\beta_r$ greater than $R$. The corresponding coefficient of
$\varsigma'_v$ is then strictly less than $C_0-R/e_v$, hence negative by~\eqref{eq:simple-occurrence-bound}.
This contradicts $\varsigma'_v\in\mathcal P$.
Thus $g_y\in\{1,s\}$ above $v$.

At $v'\ne v$ the first difference vanishes. If $g_y\ne1$ for
some $y\in\Emb(v')$, the same lemma would again give a negative coefficient of $\varsigma'_{v'}$. Hence $g_y=1$ away from
$v$.

\emph{The degree restriction.}
Whenever $g_y=s$ above $v$, we have
$w'_y=w_y s\in{}^MW_1$, so the length changes by the common
sign $\varepsilon$ in \eqref{eq:local-coherent-ascent}. The other
lengths are unchanged. By \eqref{eq:actual-degree-weight},
\[
 0=\sum_y\bigl(\len(w'_y)-\len(w_y)\bigr)
   =\varepsilon\,\#\{y\in\Emb(v):g_y=s\}.
\]
Thus $w'=w$ and $\nu'_{\mathrm{alg}}=\nu_{\mathrm{alg}}$.
Lemma~\ref{lem:base-point-specialized}(a),(b) therefore gives occurrence at this weight and a point $x^s\in E_w(\lql)$.
It is unique for the given coordinates by Theorem~\ref{thm:BP-package}(3).
Substituting $g_y=1$ in \eqref{eq:actual-stratum-E} yields
\eqref{eq:same-weight-simple-transform}.
\end{proof}

\subsection{Successive reflections}
\label{subsec:successive-signs}

Fix $x\in Z$ and $N\ge1$ as in Theorem~\ref{thm:QS-main}.
At each step we take $M_0\coloneqq\max_{v,j}|\varsigma_{v,j}|$ for the current point.
Since the bound $R$ in Theorem~\ref{thm:QS-simple-reflection} depends on these slopes, we deform to a deeper weight before each reflection.

\begin{proposition}\label{prop:successive-slope-signs}
Starting at $x$, successive deformations and simple reflections
give a point $x_*\in Z^{\mathrm{reg}}$ satisfying, for all $v\mid\ell$,
\begin{equation}
 \varsigma_{v,j}(x_*)<0\quad(1\le j<n),
 \qquad \sum_{j=1}^n \varsigma_{v,j}(x_*)>0.
 \label{eq:required-native-signs}
\end{equation}
Throughout the construction the tame level is $K^\ell$ and the
spherical Hecke eigensystem on $\mathcal H^S_{\mathcal O}$ is
congruent to $\psi_x$ modulo $\ell^N$.
\end{proposition}
\begin{proof}
At each place $v\mid\ell$ in turn, use the reflections
$s_0,s_1,\ldots,s_{n-1}$ in this order. Before each reflection,
apply Corollary~\ref{cor:dense-classical} at precision $N$ to
the current point. This preserves every $\varsigma_{v'}$ and gives a
completely refinable point $z\in Z^{\mathrm{reg}}$ with essentially
discrete series at infinity. Choose its weight in the deep open cone of the regular dominant chamber
defined by the inequalities of Theorem~\ref{thm:QS-simple-reflection}.

Evaluate $H_v$ at $z$ and put $G_b\coloneqq H_{v,b+1}-H_{v,b}$ for $1\le b<n$.
Summing the depth inequalities over the $e_v f_v$ embeddings above $v$
and dividing by $e_v$ gives
\[
 \min\{H_{v,1},G_1,\ldots,G_{n-1}\}>f_vR\ge M_0.
\]

Choose a coherent realization by Lemma~\ref{lem:choose-ascent}.
Theorem~\ref{thm:QS-simple-reflection} realizes the new refinement at the same dominant weight on this stratum.
The resulting point belongs to $Z^{\mathrm{reg}}$, so we may repeat the procedure. Write $\varsigma_{v,j}$ for the slope before each reflection.

\emph{The first reflection.}
Before $s_0$ the sum of slopes at $v$ is nonnegative by
Lemma~\ref{lem:native-positive-cone}.
By \eqref{eq:same-weight-simple-transform},
\begin{equation}
 \varsigma^{\mathrm{new}}_{v,1}=2H_{v,1}-\varsigma_{v,1},
 \qquad \varsigma^{\mathrm{new}}_{v,j}=\varsigma_{v,j}\quad(j>1),
 \label{eq:initial-simple-flip}
\end{equation}
so the sum increases by $2(H_{v,1}-\varsigma_{v,1})>0$.

\emph{The adjacent transpositions.}
For $s_b$ with $1\le b<n$, \eqref{eq:same-weight-simple-transform}
shows that only two coordinates change, with
\begin{equation}
 \varsigma^{\mathrm{new}}_{v,b}=\varsigma_{v,b+1}-G_b<0,\qquad
 \varsigma^{\mathrm{new}}_{v,b+1}=\varsigma_{v,b}+G_b>0.
 \label{eq:successive-simple-swap}
\end{equation}
The total sum stays positive and all earlier negative coordinates stay
fixed. This proves \eqref{eq:required-native-signs} at $v$.
Each reflection leaves the slopes at other places unchanged, so after
$n$ reflections per place the signs hold simultaneously.

Finally, each deformation preserves the congruences for all
$h\in\mathcal H^S_{\mathcal O}$ by
Corollary~\ref{cor:dense-classical}, and each reflection preserves
the finite automorphic representation. The ultrametric inequality gives
the same precision $N$ throughout.
\end{proof}

\section{Filtered modules and standard monodromy}
\label{sec:big-image}

We now use the signs obtained in Proposition~\ref{prop:successive-slope-signs}.
One more deformation makes the gaps between Hodge--Tate weights large while keeping the slopes $\varsigma_v$ fixed.
With the Frobenius labels reversed, the differences between the Newton slopes and the normalized Hodge sums are exactly $-\varsigma_v$.

\subsection{Weights of crystalline constituents}
\label{subsec:filtered-module}

Let $K/\Q_\ell$ have ramification index $e_K$, residue degree $f_K$ and maximal unramified subfield $K_0$.
Let $U$ be a semisimple crystalline representation of $\Gamma_K$ of dimension $m$.
Enlarge the finite coefficient field $L$ to contain the images of $K$ and to split the Frobenius polynomial and the constituents of $U$.
Write $D\coloneqq\Dcris(U)$ and fix an embedding $y_0:K_0\hookrightarrow L$.
The $f_K$ factors of $D$ are permuted cyclically by $\varphi$.
Thus a $\varphi^{f_K}$-stable subspace of $D_{y_0}$ determines a $\varphi$-stable submodule $D'\subset D$ by transport around this cycle.

Give $D'$ the induced filtration after extension to $K$ and write $D'_y$ for the factor at $y:K\hookrightarrow L$.
In the convention of~\eqref{eq:HT-convention}, put
\begin{equation}\label{eq:tN-tH-lin}
 t_N^{\mathrm{lin}}(D')\coloneqq\val\det(\varphi^{f_K}\mid D'_{y_0}),
 \qquad
 t_H^{\mathrm{lin}}(D')\coloneqq
       \frac1{e_K}\sum_{y,h}h\dim_L\operatorname{gr}^{h}D'_{y}.
\end{equation}
Weak admissibility gives $t_N^{\mathrm{lin}}(D')\ge t_H^{\mathrm{lin}}(D')$, with equality for $D$ and for each admissible direct summand \cite[\S5]{Fon94}.
Both numbers are $-f_K$ for the cyclotomic character.

Assume that the labeled weights $h_{y,1}<\cdots<h_{y,m}$ have adjacent gaps at least $\Delta>0$ at every $y$.
List the eigenvalues of $\varphi^{f_K}$ on $D_{y_0}$ with multiplicity as $\gamma_1,\ldots,\gamma_m$ and put
\[
 \delta_j\coloneqq\val(\gamma_j)-\frac1{e_K}\sum_y h_{y,j}.
\]
We use the following form of Ta\"ibi's argument \cite[Lemma~3.2.1 and proof of Thm.~3.2.2]{TaibiEigenvarieties}.

\begin{lemma}\label{lem:filtered-module}
Suppose that $\gamma_1,\ldots,\gamma_m$ are pairwise distinct and
\begin{equation}\label{eq:Taibi-bound}
 |\delta_j|<\frac{\Delta}{e_Km}\qquad(1\le j\le m).
\end{equation}
For each irreducible constituent of $U$, the indices of its Frobenius eigenvalues are precisely the indices of its Hodge--Tate weights at every embedding.
\end{lemma}
\begin{proof}
Let $D_s\subset D$ correspond to the first $s$ eigenlines, with $D_0=0$.
The graded pieces of $(D_s)_y$ with its induced filtration inject into those of $D_y$.
Let $J_{y,s}\subset\{1,\ldots,m\}$ index the $s$ weights of $(D_s)_y$.
By weak admissibility,
\begin{equation}\label{eq:indexing-prefix-inequality}
 \sum_{j=1}^s\delta_j\ \ge\
 \frac1{e_K}\sum_y
 \left(\sum_{j\in J_{y,s}}h_{y,j}-\sum_{j=1}^s h_{y,j}\right).
\end{equation}
Each parenthesis is nonnegative and is at least $\Delta$ unless $J_{y,s}=\{1,\ldots,s\}$.
The left side is less than $\Delta/e_K$ by~\eqref{eq:Taibi-bound}.
Thus $D_s/D_{s-1}$ has weight $h_{y,s}$ at every $y$.

The decomposition of $U$ into constituents splits $D$ as a filtered direct sum.
Each eigenline lies in one summand by distinctness, so the decomposition splits every $D_s$ with its induced filtration.
Only the summand containing $\gamma_s$ changes from $D_{s-1}$ to $D_s$.
It therefore acquires precisely the weight $h_{y,s}$.
\end{proof}

\subsection{The local standard representation}

Let $x=x_{\tau_x^{\Cnorm},\xi_x}\in Z^{\mathrm{reg}}$ be completely refinable and of weight $\nu_{\mathrm{alg}}(\tau_x^{\Cnorm})$.
For $v\mid\ell$ put
\[
 \rho_x^{\std}\coloneqq\rho_{\tau_x,\iota}^{\std},\qquad
 V_{x,v}\coloneqq(\rho_x^{\std}|_{\Gamma_{F_v}})^{\ssimple}.
\]

\begin{proposition}\label{prop:crystalline-data}
The representation $V_{x,v}$ is crystalline.
Its weights at $y\in\Emb(v)$ are the $h_{v,y,j}(x)$ of~\eqref{eq:HT-weights}, in increasing order for $j\in I_n$.
On each embedding factor of $\Dcris(V_{x,v})$ the eigenvalues of $\varphi^{f_v}$ are the $\alpha_{v,j}(x)$ of~\eqref{eq:alpha-normalization}, with multiplicity.
\end{proposition}
\begin{proof}
Apply Theorem~\ref{thm:standard-galois}(iii),(iv).
Crystalline representations are closed under subquotients, and exactness of the period functors preserves both multisets on semisimplification.
The coefficient weight $-w_0\nu_{\mathrm{alg}}$ has the same derived coordinates as $\nu_{\mathrm{alg}}$.
Adding $\rho$ and reversing the derived coordinates gives the positive
weights in~\eqref{eq:HT-weights}.
The standard Satake parameter has entries $1$ and $\xi_{x,v}(u_{v,i})^{\pm1}$ for $1\le i\le n$, since the twist~\eqref{eq:LC} is trivial on the $u_{v,i}$.
\end{proof}

For a point $z$ as in Proposition~\ref{prop:crystalline-data}, fix $v\mid\ell$, put $m\coloneqq2n+1$, and let
\[
 \Delta_v(z)\coloneqq\min_{\substack{y\in\Emb(v)\\-n\le j<n}}
 \bigl(h_{v,y,j+1}(z)-h_{v,y,j}(z)\bigr).
\]
Label the Frobenius eigenvalues by $\gamma_{v,j}$, $j\in I_n$, with $\gamma_{v,0}=1$ and $\gamma_{v,-j}=\gamma_{v,j}^{-1}$.
Write
\[
 C_{v,j}\coloneqq\val(\gamma_{v,j})-H_{v,j}(z).
\]
Let $K'/F_v$ be finite of degree $d_{K'}$ and relative residue degree $r$.

\begin{proposition}[Local constituents]\label{prop:local-exclusion}
Suppose the $\gamma_{v,j}^r$ are pairwise distinct and
\[
 |C_{v,j}|<\frac{\Delta_v(z)}{e_vd_{K'}m}\quad(j\in I_n),\qquad
 C_{v,j}>0\quad(1\le j<n),\qquad \sum_{j=1}^n C_{v,j}<0.
\]
Over $\lql$, $(V_{z,v}|_{\Gamma_{K'}})^{\ssimple}$ is irreducible or the sum of the trivial character and an irreducible representation of dimension $2n$.
\end{proposition}
\begin{proof}
Write $d_{K'}=e'r$, so $e_{K'}=e'e_v$ and $f_{K'}=rf_v$.
Under restriction, Frobenius eigenvalues are raised to the $r$th power, and each labeled weight list is repeated $d_{K'}$ times.
Thus the defects over $K'$ are
\[
 \val(\gamma_{v,j}^r)-\frac{d_{K'}}{e'e_v}\sum_{y\in\Emb(v)}h_{v,y,j}(z)
 =rC_{v,j},\qquad |rC_{v,j}|<\frac{\Delta_v(z)}{e_{K'}m}.
\]
Lemma~\ref{lem:filtered-module} identifies the weights of each constituent with its Frobenius labels $i_1<\cdots<i_s$.
Inside this constituent, apply weak admissibility to its first $k$ eigenlines.
The induced filtration has Hodge number at least the contribution from its first $k$ weights.
For $k=s$ we have equality of Hodge and Newton numbers.
Dividing by $r$ gives
\begin{equation}\label{eq:partial-defect-sums}
 \sum_{b=1}^k C_{v,i_b}\ge0\quad(k<s),\qquad
 \sum_{b=1}^s C_{v,i_b}=0.
\end{equation}

Hence the first defect of each constituent is nonnegative and the last nonpositive.
Since $C_{v,-j}=-C_{v,j}$, a constituent meeting the negative indices must start at $-n$, and one meeting the positive indices must end at $n$.
Consequently one constituent contains all negative indices and one contains all positive indices.
If these were different constituents, the latter would have total defect $\sum_{j=1}^n C_{v,j}<0$, even if it contained $0$.
Thus all nonzero labels occur together.
The possible remaining line has all weights zero and Frobenius eigenvalue $1$.
Its filtered module is that of the trivial character, so full faithfulness of $\Dcris$ proves the assertion \cite[\S5]{Fon94}.
\end{proof}

\subsection{A finite test for strong almost irreducibility}
For a finite extension $K/\Q_\ell$ and $m>2$, write $K^{[m]}$ for the compositum of all extensions of $K$ of degree at most $m$ in a fixed algebraic closure.
There are only finitely many such extensions, so $K^{[m]}/K$ is finite and Galois.
For this use of the compositum see \cite[proof of Cor.~3.2.3]{TaibiEigenvarieties} and, in the irreducible case, \cite[Prop.~7.5]{HS23}.

\begin{proposition}\label{prop:strong-AAI}
Let $V$ be a semisimple de Rham representation of $\Gamma_K$ over a finite extension $L/\Q_\ell$, of dimension $m>2$ with distinct labeled Hodge--Tate weights.
If $V|_{\Gamma_{K^{[m]}}}$ over $\lql$ is irreducible or the sum of a line and an irreducible representation of dimension $m-1$, then $V$ is strongly absolutely almost irreducible.
\end{proposition}
\begin{proof}
Work over $\lql$ and let $G_V^\circ$ be the identity component of the algebraic monodromy group of $V$.
Its inverse image is $\Gamma_{K'}$ for a finite Galois extension $K'/K$.
The restriction remains semisimple by Clifford's theorem, hence so does $V$ as a $G_V^\circ$-module by Zariski density.
It is multiplicity free, since two isomorphic summands would give repeated labeled weights over $K'$.

Thus $\Gamma_K$ permutes the simple $G_V^\circ$-summands.
Each stabilizer has index at most $m$, so $\Gamma_{K^{[m]}}$ preserves every summand.
The Zariski closure of every open subgroup contains $G_V^\circ$.
Hence these summands remain simple for $\Gamma_{K^{[m]}}$, and their dimensions are $(m)$ or $(1,m-1)$.
In the second case their distinct dimensions force $\Gamma_K$ itself to preserve both.
They also descend to the coefficient field by uniqueness.
The same alternatives therefore hold on every open subgroup and after every finite coefficient extension.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:QS-main}}
\label{subsec:two-scale-proof}
\begin{proof}
By Proposition~\ref{prop:successive-slope-signs} choose $x_*$ with the signs~\eqref{eq:required-native-signs} at every $v\mid\ell$.
Put $m\coloneqq2n+1$ and
\[
 C_{v,j}\coloneqq-\varsigma_{v,j}(x_*)\quad(j\in I_n),\qquad
 M_v\coloneqq\max_j|C_{v,j}|,\qquad d_v\coloneqq[F_v^{[m]}:F_v].
\]
Then
\begin{equation}\label{eq:C-signs}
 C_{v,j}>0\quad(1\le j<n),\qquad\sum_{j=1}^n C_{v,j}<0.
\end{equation}
Require the new point $z$ to satisfy
\begin{equation}\label{eq:second-gap-bound}
 \Delta_v(z)>e_vd_vmM_v\qquad(v\mid\ell).
\end{equation}
These are lower bounds on simple-coroot pairings of the shifted weight.
Together with the prescribed lower bounds they hold on a deep open cone in the regular dominant chamber.
Apply Corollary~\ref{cor:dense-classical} to $x_*$ with this cone, the prescribed hyperplanes and precision $N$.
We obtain a completely refinable $z\in Z^{\mathrm{reg}}$ satisfying~(i) and~(iv), with $\varsigma_v(z)=\varsigma_v(x_*)$ for all $v\mid\ell$.
Moreover $\psi_z\equiv\psi_{x_*}\equiv\psi_x\pmod{\ell^N}$, giving~(ii) also for the operators~\eqref{eq:L-hecke-functions} by integral linearity.

For~(iii), Proposition~\ref{prop:crystalline-data} gives the labeled weights and Frobenius eigenvalues.
For the filtered-module calculation only, label the latter by
\begin{equation}\label{eq:formal-Frobenius-reversal}
 \gamma_{v,j}\coloneqq\alpha_{v,-j}(z)\qquad(j\in I_n).
\end{equation}
This leaves the refinement of $z$ unchanged.
By~\eqref{eq:slope-identities} the weight cancels, giving
\begin{equation}\label{eq:final-defect-cancellation}
 \val(\gamma_{v,j})-H_{v,j}(z)
 =-\val(\alpha_{v,j}(z))-H_{v,j}(z)
 =-\varsigma_{v,j}(z)=C_{v,j}.
\end{equation}
Here $M_v\ge C_{v,1}>0$ since $n\ge2$.
As $\#\Emb(v)=e_vf_v$ and $m\ge5$, \eqref{eq:second-gap-bound} gives
\begin{equation}\label{eq:second-separation}
 H_{v,j+1}(z)-H_{v,j}(z)\ge f_v\Delta_v(z)>f_ve_vd_vmM_v\ge5M_v.
\end{equation}
Consequently the valuations $H_{v,j}(z)+C_{v,j}$ are strictly increasing.
Distinctness persists after raising the eigenvalues to any common positive power.

Now~\eqref{eq:C-signs} and~\eqref{eq:second-gap-bound} give the other hypotheses of Proposition~\ref{prop:local-exclusion} for $K'=F_v^{[m]}$.
Choose a finite extension of $\Q_\ell$ as coefficient field for $V_{z,v}$ by Lemma~\ref{lem:compact-field}.
Restriction to finite index preserves semisimplicity, so Proposition~\ref{prop:strong-AAI} applies at every $v\mid\ell$.
\end{proof}

\subsection{Hyperplanes for orthogonal monodromy}
\label{subsec:HS-orthogonal}

We give an explicit version of Ta\"ibi's criterion for $\SO_{2n+1}$ \cite[Cor.~3.2.3 and its proof]{TaibiEigenvarieties} (see also Hernandez and Schraen \cite[Prop.~7.6]{HS23}).
For $\rho$ as in Definition~\ref{def:strong-almost} write
\[
 m\coloneqq\dim_L V,\qquad \mathfrak a_\rho\coloneqq Z(\mathfrak g_\rho),\qquad
 \mathfrak h_\rho\coloneqq[\mathfrak g_\rho,\mathfrak g_\rho].
\]

\begin{lemma}\label{lem:orthogonal-monodromy-semisimple}
Assume $m>2$ and $\rho$ semisimple and strongly absolutely almost irreducible.

\QSPart{i} The group $G_\rho^\circ$ is reductive, with Lie algebra $\mathfrak a_\rho\oplus\mathfrak h_\rho$.
As an $\mathfrak h_\rho$-module, $V$ is absolutely simple or a direct sum of a trivial line and an absolutely simple module of dimension $m-1$.

\QSPart{ii} If $\rho$ preserves a nondegenerate symmetric form $\beta$, then $\mathfrak g_\rho$ is semisimple and its centralizer in $\mathfrak{so}(V,\beta)$ is zero.
\end{lemma}
\begin{proof}
The subgroup $\rho^{-1}(G_\rho^\circ)$ is closed of finite index, hence open and normal, with Zariski-dense image in $G_\rho^\circ$.
By Clifford's theorem the restriction remains semisimple.
Thus the unipotent radical of $G_\rho^\circ$ acts trivially on the faithful module $V$, proving reductivity.

By connectedness, the simple summands of $V_{\overline L}$ for $G_\rho^\circ$ are precisely those for $\mathfrak g_\rho$.
They are defined over a finite extension, so their dimensions are $(m)$ or $(1,m-1)$.
In the latter case the two distinct dimensions force both summands to descend to $L$.
The center acts by scalars on each summand, so each stays simple for $\mathfrak h_\rho$.
The commutator algebra acts trivially on any line.

For~(ii), suppose first there are two summands.
The larger admits no $\mathfrak h_\rho$-invariant linear form, so the summands are orthogonal and each is nondegenerate.
In both cases Schur's lemma makes every commuting endomorphism scalar on each summand.
Skew-adjointness forces these scalars to vanish.
In particular $\mathfrak a_\rho=0$.
\end{proof}

Put $m\coloneqq2n+1$. Identify the diagonal Cartan $\mathfrak t$
of $\mathfrak{so}_m$ with $n$-space by
\[
 (x_1,\ldots,x_n)\longmapsto\diag(x_1,\ldots,x_n,0,-x_n,\ldots,-x_1).
\]
Writing $e_i$ for the coordinate forms, the roots are
\[
 \Phi\coloneqq\{\pm e_i:1\le i\le n\}
      \cup\{\pm e_i\pm e_j:1\le i<j\le n\}.
\]
We next describe the subalgebras of full rank (cf.\ \cite[\S12-1]{Kan01}).

\begin{lemma}\label{lem:maximal-rank-subalgebras}
Over an algebraically closed field of characteristic zero, a semisimple Lie subalgebra of $\mathfrak{so}_{2n+1}$ of rank $n$ is conjugate under $\SO_{2n+1}$ to
\[
 \mathfrak{so}_{2k_0+1}\oplus\bigoplus_{i=1}^t\mathfrak{so}_{2k_i},
\]
acting on the corresponding orthogonal summands, with
$k_0+\cdots+k_t=n$, $k_0\ge0$ and $k_i\ge2$ for $i>0$.
For $k_0=0$ the first summand of the representation is a fixed nondegenerate line.
\end{lemma}
\begin{proof}
Conjugate a Cartan of the subalgebra to $\mathfrak t$.
Since the root spaces are one-dimensional, the roots occurring in the subalgebra form a symmetric closed subset $\Phi_0\subset\Phi$ spanning $\mathfrak t^*$.
Here closed means that the sum of two members belongs to $\Phi_0$ whenever it is a root.

The indices with $e_i\in\Phi_0$ give a full subsystem of type $B_{k_0}$.
Indeed, sums of short roots give both $e_i\pm e_j$, and no root can join these indices to the rest, since subtracting a short root would produce another.

On the remaining indices join $i$ to $j$ if $e_i\pm e_j$ occurs for at least one sign.
In a connected component choose a spanning tree and change coordinate signs so that each tree edge gives $e_i-e_j$.
Adding along paths gives every difference.
There must also be a sum $e_i+e_j$, since differences alone do not span the coordinate space.
Adding differences to this sum gives every sum, hence a subsystem of type $D_{k_i}$ with $k_i\ge2$.
These sign changes and permutations belong to the Weyl group of $B_n$.
The resulting root spaces, together with $\mathfrak t$, give exactly the indicated orthogonal blocks.
\end{proof}

In the rational Cartan $\mathfrak t_\Q$ consider the finite collection
\[
 \mathcal A\coloneqq
 \{\ker(\alpha-\beta):\alpha,\beta\in\Phi\cup\{0\},\ \alpha\ne\beta\}.
\]
It is stable under signed permutations.
For a Hodge--Tate representation preserving a symmetric form, the labeled weights occur in opposite pairs, with a zero in odd dimension.
Any arrangement in $\mathfrak t_\Q$ therefore gives the same test for membership in $\bigcup\mathcal A$.

Let $L/\Q_\ell$ be finite and $\rho:\Gamma\to\SO_m(L)$ a continuous representation of a profinite group.
Use the defining representation of $\SO_m$ on $V=L^m$.
Let $\iota_K:\Gamma_K\to\Gamma$ be continuous for a finite extension $K/\Q_\ell$ all of whose embeddings land in $L$.

\begin{proposition}[Orthogonal monodromy criterion]\label{prop:HS-orthogonal}
Suppose $V$ is semisimple and strongly absolutely almost irreducible.
If $\rho\circ\iota_K$ is Hodge--Tate and at one embedding $y:K\hookrightarrow L$ its labeled weights avoid $\mathcal A$, then $G_{\rho,\lql}^\circ$ contains a conjugate of $\SO_{2n}$.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:orthogonal-monodromy-semisimple}, $\mathfrak g_\rho$ is semisimple with zero centralizer in $\mathfrak{so}_m$.
Sen's theorem \cite[Thm.~1]{Sen73} places the Sen operator in
$(\C_\ell\otimes_{\Q_\ell} L)\otimes_L\mathfrak g_\rho$.
We take its negative if the cyclotomic character has eigenvalue $+1$, in accordance with~\eqref{eq:HT-convention}.
Choose an embedding $L\hookrightarrow\C_\ell$ whose composite with $y$ is the given inclusion of $K$.
Projection to this factor gives a semisimple element with the $y$-labeled weights as eigenvalues \cite[proof of Prop.~7.6]{HS23}.

Conjugate this element to $H\in\mathfrak t_{\C_\ell}$ and denote the corresponding conjugate of the Lie algebra over $\C_\ell$ by $\mathfrak h$.
Since $H$ avoids $\mathcal A$, the eigenspaces of $\operatorname{ad}H$ on $\mathfrak{so}_m$ are precisely $\mathfrak t_{\C_\ell}$ and the individual root lines.
The stable subspace $\mathfrak h$ is therefore the sum of its intersection with the Cartan and some of these lines.
In particular $[\mathfrak t_{\C_\ell},\mathfrak h]\subset\mathfrak h$.

Every derivation of the semisimple Lie algebra $\mathfrak h$ is inner.
For each $X\in\mathfrak t_{\C_\ell}$ there is thus $Y\in\mathfrak h$ with $[X-Y,\mathfrak h]=0$.
The centralizer is zero, so $X=Y$.
This proves that $\mathfrak g_\rho$ has rank $n$.

Apply Lemma~\ref{lem:maximal-rank-subalgebras} over $\lql$.
Lemma~\ref{lem:orthogonal-monodromy-semisimple}(i) permits only one nontrivial block.
Thus the Lie algebra is $\mathfrak{so}_{2n+1}$ or $\mathfrak{so}_{2n}$ fixing a nondegenerate line.
This includes $n=2$, since the defining module of $\mathfrak{so}_4$ is irreducible.
In characteristic zero connected algebraic subgroups are determined by their Lie algebras, giving the assertion.
\end{proof}

\subsection{Global monodromy and automorphic approximation}
\label{subsec:proof-QS-automorphic}

\begin{corollary}\label{cor:QS-large-monodromy}
In Theorem~\ref{thm:QS-main} we can also require $\rho^{\std}_{\sigma,\iota}$ to be strongly absolutely almost irreducible globally, with image in split $\SO_{2n+1}(L)$ after conjugation and finite extension of $L$, and with algebraic monodromy containing $\SO_{2n}$ over $\lql$.
It suffices to avoid the hyperplanes of Proposition~\ref{prop:HS-orthogonal} at one labeled embedding above $\ell$.
\end{corollary}
\begin{proof}
Fix $v_0\mid\ell$ and $y\in\Emb(v_0)$.
By~\eqref{eq:std-labeled-HT} and~\eqref{eq:HT-weights}, we may take as Cartan coordinates
\[
 \mathbf h_y=(h_{v_0,y,1},\ldots,h_{v_0,y,n})
            =(\nu_{n,y}+1,\ldots,\nu_{1,y}+n).
\]
The affine map $\nu\mapsto\mathbf h_y$ from the derived weight space to $\mathfrak t_\R$ is surjective.
The inverse images of the hyperplanes in $\mathcal A$ are therefore proper affine hyperplanes, which we may avoid in Theorem~\ref{thm:QS-main}.

Let $r\coloneqq\rho^{\std}_{\sigma,\iota}$ at any resulting point.
For every open subgroup of $\Gamma_F$, its preimage under a decomposition map at $v_0$ is open.
Restricting a composition series to this preimage can only refine the partition by dimensions of the constituents.
By Theorem~\ref{thm:QS-main}(iii) the local partition is $(2n+1)$ or $(1,2n)$, so the global partition is also one of these, over every finite coefficient extension.

By Theorem~\ref{thm:standard-galois} and Corollary~\ref{cor:orthogonal-standard}, $r$ is semisimple and conjugate into split $\SO_{2n+1}(\lql)$.
By Lemma~\ref{lem:compact-field}, we may take a finite coefficient field $L$ containing all images of $F_{v_0}$.
Proposition~\ref{prop:HS-orthogonal} now applies.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm:QS-automorphic}]
\textup{(i)} Proposition~\ref{prop:accessible-refinements} supplies accessible refinements $\xi_v$ at each $v\mid\ell$.
Apply Theorem~\ref{thm:BP-package}(4) to the pair $(\kappa_w,q)$ supplied by Lemma~\ref{lem:coherent-degree}.
Here $q$ need not equal $\len(w)$.
By \eqref{eq:classical-point-coordinate} the resulting point $x\in Z$ has $\psi_x=\psi_{\pi^{\Cnorm}}$.

\smallskip\noindent\textup{(ii)} Apply Theorem~\ref{thm:QS-main} with the extra hyperplanes of Corollary~\ref{cor:QS-large-monodromy}.
Theorem~\ref{thm:QS-main}(ii) and $\psi_x=\psi_{\pi^{\Cnorm}}$ give~(a).
Since $\sigma^{\Cnorm}$ is unramified outside $S$, we have $\Sigma_{\mathrm{bad}}(\sigma)\subset S'$.
Thus Theorem~\ref{thm:standard-galois}(i) gives the factorization through $\Gamma_{F,S'}$.
The remaining assertions of~(b) follow from the corollary.
\end{proof}

\end{document}